\documentclass[11pt,letterpaper,twoside]{article}
\newcommand*{\ThesisAuthor}{GPT 6.3 Astra}
\newcommand*{\ThesisInstitution}{}
\newcommand*{\ThesisDegree}{}
\newcommand*{\ThesisSupervisor}{}

\newcommand*{\ThesisTitle}{Primes with a missing digit in small bases}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=5.70in,textheight=8.52in,top=1.23in,
            hcentering,headheight=15pt,headsep=16pt,footskip=27pt]{geometry}
\usepackage[leqno]{amsmath}
\usepackage{amssymb,amsthm,booktabs,fancyhdr,tikz}
\usepackage[hidelinks,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={\ThesisTitle},pdfauthor={\ThesisAuthor},
 pdfsubject={Research thesis draft on primes with a missing digit in bases 8, 7, 6 and 5},
 pdfkeywords={prime numbers, restricted digits, base 8, base 7, base 6, base 5, bilinear sums}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}%
 {3ex \@plus .6ex \@minus .5ex}{1.25ex \@plus .2ex}%
 {\centering\normalfont\small\MakeUppercase}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}%
 {-2ex \@plus .4ex \@minus .2ex}{-.57em}%
 {\normalfont\normalsize\bfseries}}
\renewcommand\@seccntformat[1]{\csname the#1\endcsname.\enspace}
\makeatother
\numberwithin{equation}{section}
\newtheorem{mainthm}{Proposed Theorem}[section]
\newtheorem{thm}[mainthm]{Theorem}
\newcommand{\eps}{\varepsilon}
\newcommand{\word}{\Pi_{b,d}}
\newcommand{\primecount}{\pi_{b,d}}
\newcommand{\kap}{\kappa_{b,d}}
\newif\ifprintprogram
\printprogramfalse % Change to \printprogramtrue to typeset the embedded Python file.
\newtheorem{lem}{Lemma}[section]
\newtheorem{prop}[lem]{Proposition}

\newcommand{\A}{\mathcal A}
\newcommand{\M}{\mathcal M}
\newcommand{\mi}{\mathcal M^{\mathrm c}}
\newcommand{\U}{\mathcal U}
\newcommand{\PP}{\mathcal P}
\newcommand{\HH}{\mathcal H}
\newcommand{\T}{\mathcal T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\one}{\mathbf 1}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\dd}{\mathrm d}
\newcommand{\optline}[2]{\ifx#1\empty\else #2#1\par\vskip4pt\fi}
\newcommand{\blocktitle}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\begin{document}
\thispagestyle{plain}
\begin{center}
\vspace*{2mm}
{\large\bfseries\MakeUppercase{\ThesisTitle}\par}
\vspace{12pt}
{\small\optline{\ThesisAuthor}{}\optline{\ThesisInstitution}{}
 \optline{\ThesisDegree}{}\optline{\ThesisSupervisor}{Supervisor\quad}}
\end{center}
\vspace{4pt}
\begin{list}{}{\leftmargin=2.4em\rightmargin=2.4em
 \topsep=5pt\parsep=0pt\itemsep=0pt}
\item[]\small
\noindent{\footnotesize ABSTRACT.}\enspace
We study primes whose expansion in a fixed base omits one prescribed
digit. In base eight we give a proposed proof of an asymptotic formula
for every omission. We propose the same formula for the endpoint
digits in base seven. A shorter range of bilinear estimates leads to
a proposed lower bound of the expected order for the other digits in
base seven and for \(0,5\) in base six. The argument uses a partition
of the frequencies by the size of successive digital Fourier sums.
For the four remaining digits in base six and all five in base five,
we prove an obstruction to this choice of estimates. We also give
integer certificates and exact counts for all twenty-six omissions.
\end{list}

\section{Introduction}\label{sec:intro}

The prime \(127=(177)_8\) omits six of the eight octal digits.
If we require the same digit to be absent at every length, the
proportion of admissible words of length \(k\) is \((7/8)^k\).
We ask how often a prime occurs among these words.

For an integer \(b\ge 3\), fix \(0\le d<b\), set \(X=b^k\) and let
\begin{equation}\label{eq:words}
 \A(X)=\left\{\sum_{i=0}^{k-1} a_i b^i\ \bigg|\
         a_i\in\{0,\ldots,b-1\}\setminus\{d\}\right\}.
\end{equation}
Write \(A_X=\#\A(X)=(b-1)^k=X^c\), where \(c=\log_b(b-1)\), and
\[
 \word(X)=\#\{p\in\A(X)\mid p\ \text{prime}\}.
\]
We reserve \(\primecount(x)\) for the count of primes below \(x\)
whose ordinary base-\(b\) expansion omits \(d\). For \(d\ne0\)
leading zeroes are allowed, so \(\primecount(X)=\word(X)\).
If \(d=0\), every word in \eqref{eq:words} has exactly \(k\) digits
and
\begin{equation}\label{eq:union}
             \pi_{b,0}(b^k)=\sum_{j=1}^k\Pi_{b,0}(b^j).
\end{equation}

Maynard \cite[Theorem~1.1]{May} obtained the order of magnitude
of the prime count for each decimal omission. Karwatowski
\cite[Theorem~1]{Nine} treated the endpoint digits \(0,8\) in base
nine. In the smaller bases the main difficulty is to estimate bilinear
sums over a range wide enough to distinguish primes from products of
two primes. We shall use two different reductions, according to the
range available.

\medskip
\noindent{\small\textit{Mathematics Subject Classification (2020).}
Primary 11N05. Secondary 11A63, 11L07, 11N36.}

\newpage
The proportion of allowed last digits coprime to \(b\) is
\((\varphi(b)-\one_{(d,b)=1})/(b-1)\). Dividing by
\(\varphi(b)/b\) suggests the factor
\begin{equation}\label{eq:kappa}
 \kap=\frac{b}{b-1}\left(1-\frac{\one_{(d,b)=1}}{\varphi(b)}\right).
\end{equation}
The distinction is significant even for reflected digits. For example,
the omissions \(0\) and \(7\) in base eight have identical Fourier
moduli, but their factors are \(8/7\) and \(6/7\).

\begin{mainthm}\label{thm:full}
Suppose that \(b=8\) and \(0\le d\le7\), or that \(b=7\) and
\(d\in\{0,6\}\). For every fixed \(A>0\), as \(X=b^k\) tends to
infinity, the proposed estimates are
\begin{align}
 \sum_{\substack{n\in\A(X)\\ n>0}}\Lambda(n)
    &=\kap A_X+O_A(A_X(\log X)^{-A}),\label{eq:lambda}\\
 \word(X)&=\kap\frac{A_X}{\log X}
                   +O\left(\frac{A_X}{(\log X)^2}\right).\label{eq:prime}
\end{align}
For \(\pi_{b,0}(X)\), replace \(\kappa_{b,0}\) in \eqref{eq:prime}
by \(\kappa_{b,0}(b-1)/(b-2)\).
\end{mainthm}

\begin{mainthm}\label{thm:order}
If \(b=7\) and \(1\le d\le5\), or \(b=6\) and \(d\in\{0,5\}\),
the proposed bounds are
\begin{equation}\label{eq:order}
 \left(\frac{19}{100}\kap+o(1)\right)\frac{A_X}{\log X}
                  \le\word(X)\ll\frac{A_X}{\log X}.
\end{equation}
\end{mainthm}

In particular these two statements would give infinitely many primes
for each of the indicated omissions. Here \(\Lambda\) denotes the
von Mangoldt function. Each omission is considered separately.

\begin{center}
\begingroup\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}cccl@{}}
\toprule
Base & Omitted digits & \(\kap\) & Conclusion of the analysis\\
\midrule
8 & \(0,2,4,6\) & \(8/7\) & Proposed asymptotic\\
8 & \(1,3,5,7\) & \(6/7\) & Proposed asymptotic\\
7 & \(0\), \(6\) & \(7/6,\ 35/36\) & Proposed asymptotic\\
7 & \(1,2,3,4,5\) & \(35/36\) & Proposed order of magnitude\\
6 & \(0\), \(5\) & \(6/5,\ 3/5\) & Proposed order of magnitude\\
6 & \(1\), \(\{2,3,4\}\) & \(3/5,\ 6/5\) & Prime lower bound unresolved\\
5 & \(0\), \(\{1,2,3,4\}\) & \(5/4,\ 15/16\) & Prime lower bound unresolved\\
\bottomrule
\end{tabular}\par\smallskip
Table 1. Results for fixed-length words. Paired constants follow
the order of the indicated groups.
\endgroup
\end{center}

\blocktitle{Status of the prime estimates}
These arguments require independent review.
The main steps to check are the count of nonzero rational approximations
in Section~\ref{sec:pairs} and the successive choices of digit block
in Section~\ref{sec:stopping}. The integer checks concern specific
inequalities. They cannot certify the analytic reductions.

A weaker result avoids the bilinear estimate. Let \(\Omega(n)\)
count prime factors with multiplicity. Dartyge and Mauduit \cite{DM}
proved the existence of infinitely many integers with at most two
prime factors omitting \(b-1\) for \(b\ge5\).

\begin{thm}\label{thm:almost}
For every \(5\le b\le8\) and \(0\le d<b\),
\begin{align}
 \word(X)&\ll A_X/\log X,\label{eq:upper}\\
 \#\{n\in\A(X)\mid n>1,\ n\ \mathrm{squarefree},\
                      \Omega(n)\le2\}&\gg A_X/\log X.\label{eq:p2}
\end{align}
\end{thm}

The second assertion allows the entire lower bound to consist of
semiprimes. Section~\ref{sec:limit} explains why the prime argument
stops at the last two rows of Table~1, including the precise range
of moment bounds excluded by the calculation.

\section{Outline of the method}\label{sec:outline}

Write the normalised digital Fourier sum as \(s_X\). In the circle
method the main term comes from a small number of rational points,
at which the last digit determines the local factor. A positive
trigonometric kernel will be convenient when using a sieve lower
bound. For the minor arcs we need estimates of two kinds.

The Type~I estimate is a consequence of the mean of \(|s_X|\)
sampled near rational points. For Type~II we consider a product
\(nm<X\) with \(n\le N\), \(m\ll M\), \(NM=X\) and \(N\ge M\).
We retain the phases of the digital sum while summing over the
frequencies \(h=a+tY\), where \(BY=X\). This step selects precisely
the permitted low digits of \(nm\). We use the completion idea of
Wang and Wang \cite[\S5]{WW}, deriving the needed
identities directly. No prime estimate from that preprint is assumed.

After Cauchy--Schwarz, the two copies \(n,n'\) satisfy
\(n-n'=Bv\), say. The phase governing a geometric progression is
\begin{equation}\label{eq:phase}
             \frac{na-n'a'}{X}=\frac{n(a-a')}{X}+\frac{va'}Y.
\end{equation}
When \((a-a')/X\) is well approximated by zero, we count the possible
\(v\)'s and use the local second moment of the digital sum. A nonzero
approximating fraction has denominator \(\gg B\). For each \(a'\)
we can then sum in \(a\) by spacing the translated fractions. This
distinction saves a factor which is important in base six.

The choice of \(Y\) depends on \(h\). Take \(Y\) successively larger,
so that a decision made from \(h\bmod Y\) applies to all its lifts.
Very small Fourier coefficients can be discarded by an estimate in
the original integer variable. Moderate ones are treated as soon as
their second moment is small enough. The larger coefficients are few
in the sense of the first moment, and this estimate passes to the next
scale. Frequencies close to a small fraction are postponed until the
projection leaves the exceptional set or we reach the last scale.

In base eight this gives the whole range needed for Vaughan's identity.
With a shorter range we use Buchstab's identity twice. The discarded
terms are positive in the prime decomposition. We bound their effect
on the major arcs by summing over the largest remaining prime. This
part of the proof follows the principle of Maynard's sieve
decomposition \cite[\S6]{May}.

\section{Notation and structure of the proof}\label{sec:notation}

Throughout \(L=\log X\), \(\delta=1-c\), \(e(x)=\exp(2\pi i x)\)
and \(\norm{x}\) is the distance to the nearest integer. Write
\([n]_D\) for the residue of \(n\) in \([0,D)\). A sum over residues
uses these representatives. A star on a sum over residues restricts
it to reduced residues. We use \(\ll,\gg,\asymp\) with constants
independent of \(k\), allowing dependence on fixed exponents.
Finite decimals in inequalities are rational numbers.

For a power \(R=b^i\), with \(\A(1)=\{0\}\), put
\[
 s_R(x)=\frac1{R^c}\sum_{n\in\A(R)} e(nx),\quad
 F_R(x)=|s_R(x)|,\quad f(x)=F_b(x).
\]
Independence of the positions gives
\begin{equation}\label{eq:factor}
 s_{UV}(x)=s_U(x)s_V(Ux),\qquad
 F_R(x)=\prod_{j=0}^{i-1}f(b^jx)
\end{equation}
for powers \(U,V\) of \(b\). Complementing the digits gives
\(n\mapsto R-1-n\), so the masks for \(d\) and \(b-1-d\) agree
in modulus. In all our bases the allowed digits contain consecutive
integers, and \(f(x)=1\) only for \(x\in\Z\).

For a coefficient sequence \(w\) on \(1\le n<X\), let
\(T_w(h)=\sum_{1\le n<X}w(n)e(-hn/X)\). Orthogonality gives
\begin{equation}\label{eq:fourier}
 \frac1{A_X}\sum_{\substack{n\in\A(X)\\n>0}}w(n)
       =\frac1X\sum_{h\bmod X}s_X(h/X)T_w(h).
\end{equation}
Choose \(P=\lfloor L^C\rfloor\), with \(C\) sufficiently large.
For \(h/X=a/q+\eta\bmod 1\), \((a,q)=1\), \(q\le P\) and
\(|\eta|\le P/X\), set \(\omega(h)=1-X|\eta|/P\). Else set
\(\omega(h)=0\). Reduced centres have spacing at least \(P^{-2}\)
and are unique here for large \(X\). Let \(\M(w)\) and \(\mi(w)\)
denote the right side of \eqref{eq:fourier} with the additional weights
\(\omega(h)\) and \(1-\omega(h)\), respectively.

\begin{prop}[Type I]\label{prop:I}
Let \(\beta\) be the first-moment exponent in Table~\ref{tab:params}
below. For fixed \(\nu<1-\beta\) and each \(A>0\), if \(C\) is
sufficiently large, then
\begin{equation}\label{eq:I}
 \frac1X\sum_{h\bmod X}(1-\omega(h))F_X(h/X)
 \sum_{l\le X^\nu}\max_{t\le X/l}
 \left|\sum_{1\le m\le t}e(-hlm/X)\right|\ll_A L^{-A}.
\end{equation}
\end{prop}

\begin{prop}[Type II]\label{prop:II}
Suppose \(NM=X,\ X^{1/2}\le N,\ M\ge X^{m_0}\), where
\[
\begin{array}{c|cccc}
 (b,d)&(8,\ \mathrm{all})&(7,\ 0,6)&(7,\ 1\le d\le5)&(6,\ 0,5)\\ \hline
 m_0&0.308&0.320&0.413&0.413
\end{array}
\]
Let \(I_n\) be an interval of integers in \([1,2M]\), possibly empty,
on which \(nm<X\). For \(|\alpha_n|,|\gamma_m|\le1\), put
\[
 T(h)=\sum_{1\le n\le N}\alpha_n\sum_{m\in I_n}
                              \gamma_m e(-hnm/X).
\]
For each \(A>0\), if \(C\) is sufficiently large, then
\begin{equation}\label{eq:II}
 \left|\frac1X\sum_{h\bmod X}(1-\omega(h))s_X(h/X)T(h)\right|
                  \ll_A L^{-A}.
\end{equation}
\end{prop}

The absolute value in \eqref{eq:II} is taken after summing over
\(h\). Sections~\ref{sec:major}--\ref{sec:sieve} reduce the prime
estimates to these propositions. Theorem~\ref{thm:almost} uses only
the digital mean and standard sieve estimates.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small},
 box/.style={draw,inner xsep=5pt,inner ysep=5pt,align=center}]
 \node[box] (A) at (-2.8,0) {Proposed Theorem~\ref{thm:full}};
 \node[box] (B) at (2.8,0) {Proposed Theorem~\ref{thm:order}};
 \node[box] (C) at (-2.8,-1.15) {Vaughan's identity};
 \node[box] (D) at (2.8,-1.15) {Buchstab's identity};
 \node[box] (E) at (0,-2.38) {Major arcs and Propositions~\ref{prop:I}, \ref{prop:II}};
 \node[box] (F) at (-4.1,-3.7) {Local factor and\\positive kernel};
 \node[box] (G) at (0,-3.7) {Rational sampling};
 \node[box] (H) at (4.1,-3.7) {Complete lifts and\\pair counting};
 \node[box] (I) at (2.05,-5) {Digital moments};
 \draw[->](C)--(A); \draw[->](D)--(B); \draw[->](E)--(C);
 \draw[->](E)--(D); \draw[->](F)--(E); \draw[->](G)--(E);
 \draw[->](H)--(E); \draw[->](I)--(G); \draw[->](I)--(H);
\end{tikzpicture}

{\small Figure 1. The arrows indicate where each estimate is used.}
\end{center}

\section{The major arcs}\label{sec:major}

We first isolate a feature of the major arcs which allows us to use
inequalities between nonnegative functions. Put
\[
 K_P(x)=\sum_{|\ell|<P}(1-|\ell|/P)e(\ell x)
       =\frac1P\left|\sum_{0\le j<P}e(jx)\right|^2
\]
and define
\begin{equation}\label{eq:kernel}
 K(t)=\frac{b}{\varphi(b)A_X}
       \sum_{\substack{n\in\A(X)\\(n,b)=1}} K_P((n-t)/X).
\end{equation}
This function is nonnegative, bounded by \(O(P)\), and has
\(\int_0^X K(t)\,\dd t=\kap X\) by counting the last digit.

\begin{lem}[Prime variable on the major arcs]\label{lem:major}
For any fixed \(A,C>0\),
\(\M(\Lambda)=\kap+O_{A,C}(L^{-A})\).
There is also an unweighted version. Let \(u\) be a positive integer
coprime to \(b\), and let \(I_u\subseteq[X^\xi,X/u]\) be an interval,
with \(\xi>0\) fixed. Suppose \(T_w(h)\) is a sum of terms
\(\sum_{p\in I_u} e(-hup/X)\) with \(up<X\), allowing repetitions,
where \(\sum_u 1/u\ll L^{C_1}\) including repetitions. Then
\begin{equation}\label{eq:major}
 \M(w)=\frac1X\sum_u\int_{I_u}K(ut)\,\frac{\dd t}{\log t}
                         +O_{A,C,C_1,\xi}(L^{-A}).
\end{equation}
\end{lem}

\begin{proof}
There are \(O(P^3)\) frequencies. If a prime factor of \(q\) does
not divide \(b\), then \(\norm{b^i a/q}\ge1/q\) for all \(i\).
While this distance is less than \(1/(2b)\), multiplication by \(b\)
multiplies it by \(b\). In every \(\lceil\log_b q\rceil+2\) successive
places one distance is at least \(1/(2b)\). The perturbation
\(b^i|\eta|\) is \(o(1)\) for \(i<k/2\). Compactness in
\eqref{eq:factor} now gives
\(F_X(h/X)\ll\exp(-c_1 L/\log(2P))\) for some \(c_1>0\).
The trivial bounds for \(T_w\) and \(T_\Lambda\) suffice.

All remaining denominators are composed of primes dividing \(b\).
Since \(q\le P\), they divide \(X\) for large \(k\). Thus
\(\ell=X\eta\) is an integer. On each reduced class modulo \(q\)
the prime number theorem of Siegel--Walfisz
\cite[Corollary~11.21]{MV}, followed by partial summation, gives
\begin{align*}
 \sum_{p\in I_u,\ up<X} e(-hup/X)
   &=\frac{\mu(q)}{\varphi(q)}
      \int_{I_u} e(-\ell ut/X)\,\frac{\dd t}{\log t}
      +O_{D,C,\xi}((X/u)L^{-D})
\end{align*}
after summing the classes. Indeed \(p\ge X^\xi\) and \((u,q)=1\),
so the sum over reduced classes is the Ramanujan sum \(\mu(q)\).
The losses \(O(q)\) and \(O(1+|\ell|)\) are absorbed by increasing
the exponent in Siegel--Walfisz. We may take \(D\) arbitrarily large
and absorb the endpoint convention as well.

For \(\Lambda\) the same calculation with \(u=1\) uses \(\dd t\)
on \([0,X]\) instead of \(\dd t/\log t\). The part below \(\sqrt X\)
and the powers of primes dividing \(b\) cause negligible errors.
Only squarefree \(q\mid b\) remain in either main term. The identity
\[
 \sum_{q\mid\operatorname{rad}(b)}
 \frac{\mu(q)}{\varphi(q)}\sum_{a\bmod q}^{*} e(na/q)
       =\frac{b}{\varphi(b)}\one_{(n,b)=1}
\]
follows by multiplying the identities for the individual primes.
Expand \(s_X\) and sum over \(\ell\) with the triangular weights.
This gives \eqref{eq:kernel}, proving \eqref{eq:major} and the
assertion for \(\Lambda\).
\end{proof}

\section{The asymptotic formula}\label{sec:asymp}

\begin{proof}[Deduction of Proposed Theorem~\ref{thm:full}]
For base eight put \(u=0.308\), and for the endpoints in base seven
put \(u=0.320\). Write \(U=X^u\). In both cases
\begin{equation}\label{eq:vaughanrange}
          2u<1-\beta,
\end{equation}
using respectively \(\beta=0.383\) and \(0.357\).
For the constant arithmetic function \(\one(n)=1\), Vaughan's identity
in Dirichlet convolution notation is
\begin{equation}\label{eq:vaughan}
 \Lambda=\Lambda_{\le U}+\mu_{\le U}*\log
   -(\mu_{\le U}*\Lambda_{\le U})*\one
   +\mu_{>U}*(\Lambda_{>U}*\one).
\end{equation}
Subscripts restrict the support. The identity follows from
\(\Lambda*\one=\log\) and the fact that \(\mu*\one\) is the
convolution identity.

On the minor arcs the first term costs at most
\((U/A_X)^{1/2}L\) by Cauchy--Schwarz and discrete Parseval.
Partial summation in the second term costs \(O(L)\) times
\eqref{eq:I}. In the third term the variable \(l\le U^2\) has
coefficient bounded by \(\sum_{j\mid l}\Lambda(j)=\log l\), so
\eqref{eq:vaughanrange} again permits Proposition~\ref{prop:I}.

In the last term the variables \(r,m>U\) carry coefficients
\(\mu(r)\) and \(\sum_{j\mid m,\ j>U}\Lambda(j)\le L\).
If both are at most \(\sqrt X\), take \(n=r\), \(N=\sqrt X\).
Otherwise let \(n\) be the larger variable and split from \(X/U\)
downwards into intervals \(N/2<n\le N\), truncating the last at
\(\sqrt X\). The other variable lies in an interval in \([1,2X/N]\)
depending on \(n\). In all cases \(X/N\ge U\). Dividing the larger
coefficient bound by \(L\) gives Proposition~\ref{prop:II}. There
are \(O(L)\) intervals. Taking the requested saving larger by four
powers of \(L\) absorbs the losses. Lemma~\ref{lem:major} gives
\eqref{eq:lambda}.

Prime powers of exponent at least two cost \(O(\sqrt X L^2)\).
Thus the sum of \(\log p\) in the word set is
\(\kap A_X+O(A_X/L)\). In particular
\(\Pi_{b,d}(b^j)\ll (b-1)^j/j\), by splitting at \(b^{j/2}\).
For \(d\ne0\) we have
\[
 \sum_{p\in\A(X)}\log(X/p)\le
          (\log b)\sum_{j=1}^k\Pi_{b,d}(b^j)\ll A_X/k.
\]
For \(d=0\) each summand is at most \(\log b\), with the same
conclusion. Division by \(L\) gives \eqref{eq:prime}. Finally
\[
 \sum_{j=1}^k\frac{(b-1)^j}{j}
 =\frac{(b-1)^k}{k}\left(\frac{b-1}{b-2}+O(1/k)\right)
\]
by separating \(j<k/2\) and expanding \(k/j\) in the remaining
geometric sum. This proves the assertion for \eqref{eq:union}.
\end{proof}

\section{A lower bound from a shorter Type II range}\label{sec:sieve}

Set
\begin{equation}\label{eq:sieveparams}
 \alpha=0.414,\quad \sigma=0.171,\quad
 W=X^\alpha,\quad z=X^\sigma,\quad H=\sqrt X.
\end{equation}
The inequalities \(\alpha+\sigma<1-\alpha\), \(6\sigma>1\)
and \(\alpha>0.413\) will all be used. In this section \(P^-(1)=\infty\)
and \(P^-(n)\) denotes the least prime factor for \(n>1\). Write
\[
 R_l(n;t)=\one_{l\mid n}\one_{P^-(n/l)\ge t},
\]
where the second indicator is evaluated only if \(l\mid n\).

\subsection{The minorant.}
For \(1\le n<X\) put
\begin{align}
 G(n)={}&R_1(n;z)-\sum_{z\le p<W} R_p(n;z)
                   -\sum_{W\le p<H}R_p(n;p)\notag\\
 &+\sum_{\substack{z\le q<p<W\\W\le pq\le X/W}}R_{pq}(n;q).
                                                        \label{eq:G}
\end{align}
Here and below \(p,q\) in prime-factor decompositions are primes.
For \(z\le p<W\) we have
\[
 R_p(n;p)=R_p(n;z)-\sum_{z\le q<p}R_{pq}(n;q).
\]
This selects the least prime of \(n/p\) when it is less than \(p\).
The identical least-prime decomposition for \(R_1\) therefore gives
\begin{align}
 G(n)&=\one_{n=1}+\one_{n\ {\rm prime},\,n\ge H}-D(n),\label{eq:discard}\\
 D(n)&=\sum_{\substack{z\le q<p<W\\ pq<W\ {\rm or}\ pq>X/W}}
                                    R_{pq}(n;q)\ \ge0. \label{eq:D}
\end{align}
Indeed a composite \(n<X\) has a prime factor below \(H\).
The sign of \(D\) in \eqref{eq:discard} is the reason that the
discarded terms can be treated on the major arcs alone.

\begin{lem}\label{lem:Gminor}
In each case of Proposed Theorem~\ref{thm:order}, assuming
Propositions~\ref{prop:I} and~\ref{prop:II},
\(\mi(G)\ll_A L^{-A}\) for \(C\) sufficiently large in terms of \(A\).
\end{lem}

\begin{proof}
First observe that a sum with a distinguished divisor \(l\) satisfying
\(W\le l\le X/W\) and complementary variable \(r<X/l\) is a
Type~II sum for separated coefficients of modulus at most one.
For \(l>\sqrt X\) split \(l\) downwards into intervals
\((N/2,N]\) starting at \(X/W\). For \(l\le\sqrt X\), use ranges
\(M\le l<2M\) upwards from \(W\), truncated at \(\sqrt X\), and put
\(n=r\), \(N=X/M\). The shorter variable always has scale
at least \(W\). Fixed restrictions on one variable can be imposed by
zero coefficients.

We can also impose one comparison \(u(l)\le v(r)\) between
integer-valued functions in \([0,X]\) at a cost \(O(L)\). Expand
the indicator of \([0,X]\) on \(\Z/(2X+1)\Z\) at \(v(r)-u(l)\).
Its normalised Fourier coefficients are \(O(1/(1+|j|))\) for
\(|j|\le X\) by a geometric progression, and each character
separates. Strict comparisons are handled in the same way.
This proves the required bound for the last two sums of
\eqref{eq:G}, taking \(l=p\) or \(pq\). The pair \(p>q\) is
determined by \(l\), and \(P^-(1)\) can be replaced by \(X\).

For the first two sums fix \(l_0=1\), or a prime \(z\le l_0<W\).
Use inclusion-exclusion over primes less than \(z\) dividing
\(n/l_0\), ordered increasingly. Terms for which the product of
\(l_0\) and all selected primes is less than \(W\) are Type~I
with modulus below \(W\) and an unrestricted cofactor. The modulus
determines \(l_0\) and the selected primes. We have
\(\alpha<1-\beta\) in both bases.

In every other term stop at the first selected prime \(p_*\) making
the product \(l\) at least \(W\). We then have
\(W\le l<Wz<X/W\). The unused selections sum exactly to
\[
 \sum_{\substack{j\mid r\\p\mid j\ \Rightarrow\ p_*<p<z}}\mu(j)
       =\one_{\text{no prime in }(p_*,z)\text{ divides }r},
 \qquad r=n/l .
\]
This is the comparison \(\max(\{p<z:p\mid r\}\cup\{1\})\le p_*\).
The integer \(l\) determines the initial selection, its sign and
\(p_*\). Thus these terms are of Type~II. All losses are at most
fixed powers of \(L\), which can be absorbed in the propositions.
\end{proof}

\subsection{Estimating the discarded terms.}
We give a rational upper bound with some room to spare. The measure
of a prime range with exponent in \([x,x+w]\), weighted by \(1/p\),
is at most \(w/x+o(1)\) for fixed \(x,w>0\), by Mertens' theorem.
All boxes below are fixed as \(X\) tends to infinity.

\begin{lem}\label{lem:D}
In the notation of \eqref{eq:D},
\[
             \M(D)\le(0.81+o(1))\kap/L .
\]
\end{lem}
\begin{proof}
The cofactor \(n/(pq)=1\) costs \(O(P^3 W^2/X)=o(L^{-1})\).
Otherwise write it as \(r_1\cdots r_l\), with
\(q\le r_1\le\cdots\le r_l\) prime. The condition \(6\sigma>1\)
gives \(1\le l\le3\). After \(p,q,r_1,\ldots,r_{l-1}\) are fixed,
the last prime lies in an interval with lower endpoint at least
\(q\), and product less than \(X\). Thus Lemma~\ref{lem:major}
applies with \(u=pq r_1\cdots r_{l-1}\). Its reciprocal sum is
bounded, by Mertens' theorem, since every prime is at least \(z\).

Partition \([\sigma,\alpha)\) into \(120\) equal intervals of length
\(w=(\alpha-\sigma)/120\). Suppose \(\log_X p,\log_X q\) lie in
intervals with left endpoints \(x,y\), respectively. We need only
boxes with \(y\le x\), and omit a box whenever
\[
             x+y\ge\alpha,\qquad x+y+2w\le1-\alpha
\]
both hold. Put \(c_0=1-x-y\). We must have \(ly<c_0\).
By \eqref{eq:kernel} and positivity, the last prime contributes
at most
\[
 \frac{1}{XyL}\int_0^{X/u}K(ut)\,\dd t
                =\frac{\kap}{uyL}
\]
to the main term. Every earlier \(r_i\) is at most \(X^{c_0/2}\)
since \(r_i\le r_l\). On dropping the remaining ordering restrictions,
each earlier reciprocal prime sum is at most \(V+o(1)\), where
\[
 V=\max\left(0,\frac12\left(\frac{c_0}{2y}-\frac{2y}{c_0}\right)\right).
\]
Here we used \(\log t\le(t-t^{-1})/2\) for \(t\ge1\), which follows
by differentiation. Consequently an upper bound for the coefficient
of \(\kap/L\) at fixed \(l\), up to \(o(1)\), is
\begin{equation}\label{eq:boxes}
        \sum_{\text{retained boxes},\ ly<c_0}
                  \frac{w^2 V^{\,l-1}}{xy^2},
             \qquad V^0=1.
\end{equation}
The rational sums for \(l=1,2,3\) are less than \(0.625,0.117,0.063\),
respectively, as verified in Appendix~\ref{app:numeric}. Their sum
is less than \(0.81\).
\end{proof}

\begin{proof}[Deduction of Proposed Theorem~\ref{thm:order}]
For primes at least \(H\), Lemma~\ref{lem:major} gives a major
contribution at least
\[
 \frac1{XL}\int_H^X K(t)\,\dd t+O(L^{-2})
                 =\frac{\kap+o(1)}{L},
\]
since \(K(t)\ll P\). The single integer \(1\) contributes
\(O(P^3/X)\) on the major arcs. By \eqref{eq:discard},
Lemmas~\ref{lem:Gminor} and~\ref{lem:D}, and \eqref{eq:fourier},
\[
 \frac{1+\word(X)}{A_X}\ \ge\
 \frac1{A_X}\sum_{\substack{n\in\A(X)\\n>0}}G(n)
 \ \ge\ \frac{0.19\kap+o(1)}L .
\]
The upper bound is \eqref{eq:upper}, proved below.
\end{proof}

\section{Digital moments and rational sampling}\label{sec:digital}

For \(R=b^j\) and \(0\le l<R\), define the cell maximum
\[
 U_R(l)=\sup_{0\le x\le1}F_R((l+x)/R).
\]
We give all exponents used in the prime argument together. The
variable \(\mu_0=\log_X M\) is distinct from the M\"obius function
\(\mu\). In base six the moment used to decide when to stop depends
on \(\mu_0\). The moment used to remove small coefficients is the
same throughout this base.

\begin{center}
\setcounter{table}{1}\refstepcounter{table}\label{tab:params}
\begingroup\small\setlength{\tabcolsep}{3.8pt}
\begin{tabular}{@{}lccccccccc@{}}
\toprule
Case& \(\mu_0\) & \(\beta\) & \(t\) & \(g\) & \(p\) &
 \(g_1\)& \(h\)& \(z_0\)& \(r\)\\
\midrule
8 all & \([.308,.500]\)&.383&.065&.351&\(4/3\)&.351&.067&.185&.145\\
7 ends& \([.320,.500]\)&.357&.080&.345&\(4/3\)&.345&.082&.211&.160\\
7 inner& \([.413,.500]\)&.400&.080&.384&\(4/3\)&.384&.082&.260&.210\\
6 ends& \([.413,.450]\)&.383&.102&.382&\(5/4\)&.382&.104&.305&.229\\
6 ends& \([.450,.500]\)&.383&.102&.382&\(4/3\)&.388&.104&.305&.229\\
\bottomrule
\end{tabular}\par\smallskip
Table \thetable. Parameters for Type~II. An end means \(d=0\) or \(b-1\).
\endgroup
\end{center}

The parameter \(h\) in Table~\ref{tab:params} is an exponent. We
write \(h_0\) for this exponent below when \(h\) is also a frequency.
For the four interior digits of base six and all of base five, use
\(\beta=0.475\) in the first-moment estimates alone.

\begin{lem}[Moment estimates]\label{lem:mom}
In all cases \(\sum_{l<R}U_R(l)\ll R^\beta\).
In the rows of Table~\ref{tab:params} let \(p_0=5/4\) in base six and
\(p_0=4/3\) otherwise. Then, for some fixed \(\eta_0>0\),
\begin{align}
 \sum_{l<R} U_R(l)^{p_0}&\ll R^{(2-p_0)g-\eta_0},
 &\sum_{l<R} U_R(l)^p&\ll R^{(2-p)g_1},\label{eq:moment}\\
 \sum_{l<R} U_R(l)^2&\ll R^\delta,\qquad &&\delta<t.\label{eq:second}
\end{align}
\end{lem}

\begin{proof}
Following the comparison in \cite[Lemma~10.2]{May}, consider
\[
 (\T_v G)(x)=\sum_{a=0}^{b-1} f((a+x)/b)^v G((a+x)/b).
\]
Then \(\T_v^j\one(x)=\sum_{l<R}F_R((l+x)/R)^v\).
Divide \([0,1]\) into \(m_*\) equal cells. For a starting cell \(i\)
the branch \(a\) has image
\([k/(bm_*),(k+1)/(bm_*)]\), \(k=am_*+i\), contained in cell
\(\lfloor k/b\rfloor\). A matrix with row \(i\) and entries
given by upper bounds on the branch weights dominates every branch
product along that path. Endpoints follow by continuity.

If \(V\) is this matrix and \(Vv_0\le\lambda v_0\) for \(v_0>0\),
we have
\[
     \sum_{l<R}U_R(l)^v
       \le\sum_{i<m_*}(V^j\one)_i
       \le \lambda^j\frac{\sum_i (v_0)_i}{\min_i(v_0)_i}.
\]
Indeed, for each path we may bound the maximum over initial cells
by the sum of the bounds for those cells. This accounts for the
separate suprema over \(x\). Appendix~\ref{app:numeric} gives strict
integer comparisons \(\lambda<b^\beta\) at \(v=1\) and the
corresponding strict comparisons for \eqref{eq:moment}. There are
finitely many rows, so some common \(\eta_0>0\) exists.

For the second moment use \(G=|s_R|^2\). On an interval \(I\)
of length \(1/R\) one has \(\sup_I G\le R\int_I G+\int_I|G'|\).
Parseval gives \(\int_0^1 |s_R|^2=R^{-c}\) and
\(\int_0^1|s_R'|^2\le(2\pi R)^2R^{-c}\). Thus the sum of squared
maxima is at most \((1+4\pi)R^{1-c}\). The comparisons \(\delta<t\)
are checked by raising \(b^{1-t}<b-1\) to integer powers.
\end{proof}

We shall use the following two forms of rational sampling. Grid
points are \(x=a/Y\), \(0\le a<Y\). Distances between points on the
circle are measured modulo one. Constants in the radii are fixed.

\begin{lem}[Spacing]\label{lem:space}
For centres \(\xi\) of mutual spacing \(\gg1/V\), \(V\ge1\), and
\(1\le E\le Y\),
\begin{equation}\label{eq:space}
 \sum_\xi\sum_{\norm{x-\xi}\ll E/Y}F_Y(x)
       \ll (VE)^\beta+VEY^{\beta-1}.
\end{equation}
The sum over the centres alone satisfies
\(\sum_\xi F_Y(\xi)\ll V^\beta+VY^{\beta-1}\).
\end{lem}
\begin{proof}
Round \(E\) up to a power of \(b\) and \(T=\min(V,Y/E)\) down
to a power of \(b\), after rounding \(E\). In \eqref{eq:factor}
retain the first block of size \(T\) and the last block of size \(E\).
Each first-block cell meets the neighbourhoods of \(O(1+V/T)\) centres.
For one centre each residue \(a\bmod E\) occurs \(O(1)\) times,
so the last factor contributes \(O(E^\beta)\). Summing the first-cell
maxima gives \(O((1+V/T)(TE)^\beta)\), proving the assertion. For
the centres alone retain just the first block of size comparable
to \(\min(V,Y)\).
\end{proof}

For an integer \(q\) write \(q=d_0 l\), with all prime factors of
\(d_0\) dividing \(b\) and \((l,b)=1\). Let \(D\) be the least
power of \(b\) at least \(d_0\), and \(R_0\) the least power of \(b\)
divisible by \(d_0\). We distinguish \(D\) and \(R_0\) because they
need not be comparable in base six. We have
\begin{equation}\label{eq:clear}
                 D\le R_0\le d_0^3 .
\end{equation}
Indeed \(b^{\lfloor\log_2 d_0\rfloor}\) is divisible by \(d_0\)
and \(b\le8\). Both powers are \(1\) if \(d_0=1\).

\begin{lem}[Two separated blocks]\label{lem:refined}
Let \(H_1,E\) be powers of \(b\). If \(R_0 E H_1^4\le Y\), then
\begin{equation}\label{eq:refined}
 \sum_{\substack{H_1/b<l\le H_1\\(l,b)=1}}
 \sum_{j\bmod d_0l}^{*}
 \sum_{\norm{x-j/(d_0l)}\ll E/Y}F_Y(x)
             \ll (DE)^\beta H_1^{2t}\le (DEH_1)^\beta
\end{equation}
in the rows of Table~\ref{tab:params}.
\end{lem}
\begin{proof}
Put \(V=H_1^2\). Use the successive blocks of sizes
\[
       D,\quad R_0/D,\quad V,\quad V,\quad
               Y/(R_0 EV^2),\quad E.
\]
Discard the second and fifth factors. Bound the product of the two
\(V\)-factors by half the sum of their squares. In either case the
argument \(R_0 w x\), with \(w=1\) or \(V\), lies within \(O(1/V)\)
of \((R_0/d_0)wj/l\). The multiplier permutes reduced residues
modulo \(l\). The distinct fractions as \(l,j\bmod l\) vary have
spacing at least \(1/H_1^2\), so a \(V\)-cell allows \(O(1)\) such
pairs. For fixed \(l,j\bmod l\) the original centres have spacing
\(1/d_0\), hence \(O(1)\) choices per \(D\)-cell. For a fixed centre each residue modulo \(E\)
occurs \(O(1)\) times in its neighbourhood. Summing the three
maxima at orders \(2,1,1\) gives \eqref{eq:refined}, since
\(2t<\beta\). The discarded block \(R_0/D\) lets us use \(D^\beta\)
for the cost of the first block while ensuring exact divisibility
when multiplying a fraction.
\end{proof}

\section{Type I and almost primes}\label{sec:typeI}

\begin{proof}[Proof of Proposition~\ref{prop:I}]
For \(h,l\), choose the integer nearest \(hl/X\) and divide by \(l\).
On reducing the result write \(h/X=a/q+\eta\) with \(q\mid l\) and
\(l|\eta|=\norm{hl/X}\). The geometric progression in \eqref{eq:I}
is bounded by \(O(X/(l(1+X|\eta|)))\).
Group \(q\asymp Q\) and \(1+X|\eta|\asymp E\) geometrically.
Summing \(1/l\) over multiples of \(q\) costs \(O(L/Q)\).
The reduced centres are separated by \(\gg Q^{-2}\), so
Lemma~\ref{lem:space} bounds the contribution of a group by
\begin{equation}\label{eq:Ibound}
 L\{Q^{2\beta-1}E^{\beta-1}+QX^{\beta-1}\}
\end{equation}
up to an absolute factor. The second term saves a power of \(X\).
For the first term, if \(\max(Q,E)\gg P^{1/6}\) we save a fixed
power of \(P\) since \(\beta<1/2\). Otherwise the major-arc weight
gives \(1-\omega(h)\ll P^{-5/6}\). There are \(O(L^2)\) groups,
so increasing \(C\) proves the proposition.
\end{proof}

\subsection{Divisibility in the word set.}
Let \(\A^*=\{n\in\A(X)\mid(n,b)=1\}\), \(T=\#\A^*\asymp A_X\).
Write \(T_l=\#\{n\in\A^*:l\mid n\}\), and let \(\tau\) denote the
divisor function. We shall need an estimate with arbitrary fixed
divisor weights. For any \(A,K>0\),
\begin{equation}\label{eq:dist}
 \sum_{\substack{l\le X^{0.520}\\(l,b)=1}}
       \tau(l)^K |T_l-T/l|\ll_{A,K}T L^{-A}.
\end{equation}

To prove this let \(F^*_X\) denote the absolute normalised Fourier
sum for \(\A^*\). Its first digit factor is changed, so
\(F^*_X(x)\le F_{X/b}(bx)\). The first-moment cell estimate still
holds with a constant factor at most \(b\). For example summing
the first \(R\)-block maxima uses \(b\) copies of the sum at \(R/b\).
Orthogonality modulo \(l\) bounds \(|T_l-T/l|/T\) by
\(l^{-1}\sum_{j=1}^{l-1}F^*_X(j/l)\). Reduce the fractions and
group the denominators \(q\asymp Q\), \(q>1\). Since
\[
 \sum_{m\le X}\frac{\tau(qm)^K}{qm}
       \ll_K\frac{\tau(q)^K}{q}L^{O_K(1)},
\]
the bound for a group from Lemma~\ref{lem:space} is
\[
 \ll_{\eps,K} L^{O_K(1)}Q^\eps
               \{Q^{2\beta-1}+QX^{\beta-1}\}.
\]
The displayed divisor estimate follows by submultiplicativity
and the Euler product with local factor \(1+O_K(1/p)\).
Take \(\eps\) small and fixed. Since \(\beta\le0.475\), this suffices
for \(Q\ge L^{C_2}\) with \(C_2\) sufficiently large. For smaller
\(Q\) we have \((q,b)=1\), so the decay argument in
Lemma~\ref{lem:major} applies even after the first factor is removed.
This proves \eqref{eq:dist}.

\subsection{The upper bound.}
Put \(Z=X^{1/4}\), and use squarefree \(l\le Z\) coprime to \(b\).
Let \(G_0=\sum_l1/\varphi(l)\gg\log Z\), by the positive density
of squarefree integers coprime to \(b\) and partial summation.
Choose \(y_l=\mu(l)/(\varphi(l)G_0)\) on this support and zero
elsewhere, and define
\(\lambda_d/d=\sum_{d\mid l}\mu(l/d)y_l\).
Then \(\lambda_1=1\), \(|\lambda_d|\le d/\varphi(d)\le\tau(d)\)
on the support, and
\[
 \sum_{d,e}\frac{\lambda_d\lambda_e}{[d,e]}
 =\sum_l\varphi(l)\left(\sum_{l\mid d}\frac{\lambda_d}{d}\right)^2
 =\sum_l\varphi(l)y_l^2=G_0^{-1},
\]
where \([d,e]\) denotes the least common multiple. Bounding the
primes above \(Z\) by
\(\sum_{n\in\A^*}(\sum_{d\mid n}\lambda_d)^2\) and using
\eqref{eq:dist} with \(K=4\) gives \(O(T/L)\), since \([d,e]\le Z^2\).
The smaller primes and primes dividing \(b\) are negligible.

\subsection{The two-factor lower bound.}
We include the squarefree reduction to avoid any convention on the
multiplicity of factors in the weighted sieve. Set
\(\mathcal B=\{n\in\A^*\mid \mu(n)^2=1\}\), and put
\(C_b=\prod_{p\nmid b}(1-p^{-2})>0\).
For squarefree \(l\) coprime to \(b\), the formal local density is
\begin{equation}\label{eq:square}
 \sum_{(j,b)=1}\frac{\mu(j)}{[l,j^2]}
              = C_b\prod_{p\mid l}\frac1{p+1}.
\end{equation}
This follows by considering separately the primes dividing \(l\).
Write \(g_*(p)=1/(p+1)\) for \(p\nmid b\), and \(g_*(p)=0\)
otherwise, extending multiplicatively on squarefree integers.
With \(D=X^{0.516}\) we claim
\begin{equation}\label{eq:sqdist}
 \sum_{l\le D}\mu(l)^2\tau(l)^K
 \left|\#\{n\in\mathcal B:l\mid n\}-TC_b g_*(l)\right|
                  \ll_{A,K} T L^{-A}.
\end{equation}

Expand \(\mu(n)^2=\sum_{j^2\mid n}\mu(j)\) and first restrict to
\(j\le R=X^{0.002}\). Then \([l,j^2]\le DR^2=X^{0.520}\).
For fixed least common multiple \(m\) there are at most \(\tau(m)^2\)
pairs, so \eqref{eq:dist} applies. The main-term tail after summing
in \(l\) is \(O_K(T R^{-1/2}L^{O_K(1)})\). Indeed
\[
 \sum_{l\le D}\frac{\tau(l)^K(l,j^2)}l
 \le\sum_{e\mid j^2}\varphi(e)
             \sum_{\substack{l\le D\\ e\mid l}}\frac{\tau(l)^K}l
 \ll_K \tau(j^2)^{K+1}L^{O_K(1)},
\]
and \(\tau(j^2)^{K+1}\ll_K j^{1/2}\).

For the actual tail, the number of \(n\in\A^*\) divisible by some
\(j^2\) with \(j>R\) is
\[
 \ll T/R+O_{A'}(TL^{-A'})+ X^{0.740}.
\]
Use \eqref{eq:dist} up to \(j=X^{0.260}\), and then
\(\sum_{j>X^{0.260}}X/j^2\). The final power is negligible since
\(c\ge\log_5 4>0.86\). Each \(n\) costs at most \(\tau(n)^{K+2}\)
in the weighted tail. For every fixed \(J\),
\(\sum_{n\in\A^*}\tau(n)^J\ll_J T L^{O_J(1)}\).
To see this, remove a possible prime above \(\sqrt X\) and pack the
remaining prime factors successively into products at most \(\sqrt X\),
starting a new group only when necessary. There are at most three
groups, since the product of any two successive groups exceeds
\(\sqrt X\). Thus
\(\tau(n)^J\le2^J\sum_{d\mid n,\ d\le\sqrt X}\tau(d)^{3J}\).
Sum and apply \eqref{eq:dist}. Cauchy--Schwarz now proves
\eqref{eq:sqdist} by taking \(A'\) sufficiently large.

Apply the dimension-one weighted sieve of Greaves
\cite[Chapter~5, Proposition~1]{GreavesBook} with the admissible
constant \(\delta_2=0.044560\) of \cite[(1.4)]{Greaves}.
The required dimension relation
\(\sum_{w\le p<v}g_*(p)\log p=\log(v/w)+O_b(1)\)
follows from Mertens' theorem, and \(0\le g_*(p)\le1/3\).
The weighted remainder is supplied by \eqref{eq:sqdist}, even with
weights \(3^{\Omega(l)}\) on squarefree \(l\). Finally
\[
 n<X<D^{1.95},\qquad 0.516\cdot1.95=1.0062,\qquad
                       1.95<2-\delta_2 .
\]
The sieve gives \(\gg TC_b/\log D\) elements with at most two
distinct prime factors. They are squarefree, and removing \(1\)
costs at most one element. This proves Theorem~\ref{thm:almost}.

\section{Projections close to rational points}\label{sec:proj}

We now prove Proposition~\ref{prop:II}. Write
\(\mu_0=\log_X M\) and use the corresponding row of
Table~\ref{tab:params}. Set
\[
 Q_*=X^{h_0},\qquad Z_*=X^{z_0},\qquad
 B=b^i,\quad Y=X/B,\quad J=N/B=Y/M,\quad \rho=B^{-\delta}.
\]
The symbol \(h_0\) denotes the column headed \(h\). We shall only
use scales with \(Y\ge M\), \(B\gg X^r\).
Let \(\PP_B\) consist of the residues \(a\bmod Y\) for which
\begin{equation}\label{eq:proj}
         Y\norm{q a/Y}\le Z_*\quad\text{for some }1\le q\le Q_*.
\end{equation}
Their lifts \(\HH_B\) are the frequencies \(h\bmod X\) such that
\([h]_Y\in\PP_B\). If \(B\mid B'\), then \(\HH_B\subseteq\HH_{B'}\),
since the distance of \(qh\) to \(Y\Z\) can only decrease when \(Y\)
is replaced by a divisor. Every frequency with \(\omega(h)>0\)
belongs to every \(\HH_B\) for large \(X\), as \(P^2\le Z_*\).

\begin{lem}\label{lem:pmass}
With \(F(a)=F_Y(a/Y)\), we have
\begin{equation}\label{eq:pmass}
 \sum_{a\in\PP_B} F(a)\ll L^3
 \begin{cases}
 Z_*^\beta &\mathrm{if}\ Y\ge b^8 Z_* Q_*^3,\\
 (Z_*Q_*)^\beta &\mathrm{otherwise}.
 \end{cases}
\end{equation}
\end{lem}
\begin{proof}
Reduce the fraction in \eqref{eq:proj} to \(j/q_1\). The error
is at most \(Z_*/(q_1Y)\). For \(q_1\asymp Q\) the centres have
spacing \(\gg Q^{-2}\), so \eqref{eq:space} with \(E\asymp Z_*/Q\)
gives \(O((QZ_*)^\beta)\), since \(h_0+z_0<\mu_0\) and \(Y\ge M\).

For the first bound write \(q_1=d_0l\) as in \eqref{eq:clear},
fix \(d_0\), let \(H_1/b<l\le H_1\) and round
\(bZ_*/(d_0H_1)\) upwards to a power \(E\) of \(b\).
Then \(DEH_1\ll_b Z_*\), and
\[
 R_0 E H_1^4\le b^2 Z_*d_0^2 H_1^3\le b^5 Z_* Q_*^3.
\]
Lemma~\ref{lem:refined} gives the desired bound. There are at most
two distinct prime divisors of \(b\), hence \(O(L^2)\) choices of
\(d_0\) and \(O(L)\) choices of \(H_1\).
\end{proof}

\begin{lem}[One frequency]\label{lem:one}
Suppose \(h/X=a/q+\eta\bmod1\), \((a,q)=1\), and
\(T_0=q(1+X|\eta|)\le X\). Then
\begin{equation}\label{eq:one}
       \frac{|T(h)|^2}{X^2}\ll L\left(
             \frac1{T_0}+\frac1M+\frac{T_0}X\right).
\end{equation}
\end{lem}
\begin{proof}
Cauchy--Schwarz in \(m\), followed by expansion and summation over
\(I_n\cap I_{n'}\), bounds the numerator by
\[
          O\left(X\sum_{|v|\le N}\min(M,\norm{vh/X}^{-1})\right).
\]
If \(T_0\le M/4\), then \(qN|\eta|\le1/4\). For \(q\nmid v\)
the distance is at least \(3\norm{va/q}/4\), so these terms cost
\(O((N+q)L)\) inside the sum. For \(v=qj\ne0\) the distance is
\(|qj\eta|\). Their sum is \(O(MN/q)\) for \(X|\eta|\le1\) and
\(O(L/(q|\eta|))\) otherwise. The term \(v=0\) costs \(M\).
This proves the required estimate in this case.

Otherwise put \(R=\lceil16\max(N,T_0)\rceil\). Dirichlet
approximation gives a reduced \(a'/q'\) with \(q'\le R\) and
\(|h/X-a'/q'|\le1/(q'R)\), taking compatible representatives.
If the two fractions are equal, \(q'=q\ge T_0-X/R\ge3M/16\).
If distinct, \(1\le q/R+q'q|\eta|\) gives \(q'\gg X/T_0\).
Every block of at most \(q'\) consecutive \(v\)'s gives a subset of
a translated \(1/q'\)-grid, displaced by at most \(1/q'\). Its cost
is \(O(M+q'L)\). Thus the full sum is
\[
 \ll (1+N/q')(M+q'L)\ll L(N+T_0+X/T_0).
\]
This proves \eqref{eq:one}. In particular it allows \(T_0>M\).
\end{proof}

\begin{lem}[Last projection]\label{lem:last}
Take \(B_*=b^{\lfloor rk\rfloor}\). Then
\begin{equation}\label{eq:last}
 \frac1X\sum_{h\in\HH_{B_*}}(1-\omega(h))F_X(h/X)|T(h)|
                  \ll_A L^{-A}.
\end{equation}
\end{lem}
\begin{proof}
Write \(Y_*=X/B_*\). There exist \(1\le q\le Q_*\) and
\(j\in\Z\) with \(|qh-jY_*|\le Z_*\). Reduce \(j/(B_*q)\)
to \(a'/q'\). Then
\[
 q'\mid B_*q,\quad |\eta|=|h/X-a'/q'|\le Z_*/(qX),
      \qquad T_0=q'(1+X|\eta|)\ll B_*Z_* .
\]
Write \(q=d_0l\), \(q'=d'_0l'\) with the same prime-factor
convention as before. We have \(l'\mid l\), \(d'_0\mid B_*d_0\).
Group by \(d'_0\) and by powers of \(b\) rounding \(l'\) and
\(1+X|\eta|\) up to \(H_1,E\). The power clearing \(d'_0\)
is at most \(B_*d_0^3\). Thus in each nonempty group
\[
 R'_0 EH_1^4\ll B_*d_0^3(Z_*/q)l^4
        \le B_* Z_* Q_*^3\ll X^{r+z_0+3h_0}=o(X).
\]
All these inequalities need only one original witness \(q\) for
the group. The parameters on the left depend solely on its indices.
Lemma~\ref{lem:refined} bounds the mass of a group by
\(O(T^\beta)\) for \(T=d'_0H_1 E\asymp T_0\), counting a frequency
only once if it has multiple witnesses. In this proof \(T\) without an
argument denotes a size parameter.

Lemma~\ref{lem:one} gives a contribution, before \(1-\omega\), of
\[
        \ll L^{1/2}\{T^{\beta-1/2}
                    +T^\beta M^{-1/2}+T^{\beta+1/2}X^{-1/2}\}.
\]
The last two terms save a power of \(X\) by
\(2\beta(r+z_0)<\mu_0\) and \((1+2\beta)(r+z_0)<1\).
If \(T\ge P^{1/6}\), the first saves a power of \(P\).
Otherwise \(1-\omega(h)\ll P^{-5/6}\). Summing over \(O(L^4)\)
groups and increasing \(C\) proves the lemma.
\end{proof}

\section{Complete lifts and small coefficients}\label{sec:completion}

Let \(\U\subseteq\{0,\ldots,Y-1\}\). Define
\begin{align}
 \Sigma_B(\U)&=\frac1X\sum_{a\in\U}\sum_{j=0}^{B-1}
                s_X((a+jY)/X)\,T(a+jY),\label{eq:sigma}\\
 W_B(\U)&=\sum_{a\in\U}F(a),\qquad
 V_B(\U)=\sum_{a\in\U}F(a)^2,\qquad F(a)=F_Y(a/Y).
                                                               \label{eq:WV}
\end{align}
A complete lift includes every \(a+jY\) above its residue \(a\).
The next two estimates use this completeness in different ways.

\begin{lem}[Completion identity]\label{lem:complete}
For \(v\in\Z\), \(r_v=[v]_B\), we have
\begin{equation}\label{eq:complete}
 \sum_{j=0}^{B-1}s_X\left(\frac{a+jY}X\right)
          e\left(-\frac{v(a+jY)}X\right)
   =\rho^{-1}\one_{\A(B)}(r_v)s_Y(a/Y)
                      e\left(-\frac{a(v-r_v)}X\right).
\end{equation}
\end{lem}
\begin{proof}
In \eqref{eq:factor} take the low block \(B\) first. The high factor
is \(s_Y(a/Y)\) by periodicity. In the low sum, orthogonality modulo
\(B\) selects the residue \(r_v\), with factor \(B/B^c=\rho^{-1}\).
\end{proof}

\begin{lem}[Small coefficients]\label{lem:small}
For any power \(Y\mid X\) of the base,
\begin{equation}\label{eq:small}
          |\Sigma_B(\U)|\ll_\eps X^\eps V_B(\U)^{1/2}.
\end{equation}
In particular, if \(F(a)<Y^{-g}\) throughout \(\U\), then
\(V_B(\U)\ll Y^{-\eta_0}\).
\end{lem}
\begin{proof}
Collect the products \(v=nm\) in \(T\). Every coefficient is
bounded by \(\tau(v)\ll_\eps X^\eps\). By \eqref{eq:complete},
writing \(v=Bw+r_v\) gives the upper bound
\[
 \frac{O_\eps(X^\eps)}{\rho X}
    \sum_{r_v\in\A(B)}\sum_{0\le w<Y}
       \left|\sum_{a\in\U}s_Y(a/Y)e(-aw/Y)\right|.
\]
We extended the ranges after taking absolute values. The sum over
\(r_v\) supplies \(\rho B\). Cauchy--Schwarz and Parseval on
\(\Z/Y\Z\) prove \eqref{eq:small}. In particular there is no loss
\(B^\delta\) in this estimate. The second assertion follows from
\(F(a)^2\le Y^{-(2-p_0)g} F(a)^{p_0}\) and \eqref{eq:moment}.
\end{proof}

\begin{lem}[Bilinear second moment]\label{lem:cs}
Put \(K_M(x)=\min(1,1/(M\norm{x}))\), interpreted as \(1\) at
integers. Then
\begin{equation}\label{eq:cs}
 |\Sigma_B(\U)|^2\ll\frac{\tau(B)}{\rho NJ}
   \sum_{a,a'\in\U}F(a)F(a')
   \sum_{\substack{n,n'\le N\\ n\equiv n'\pmod B}}
               K_M\left(\frac{na-n'a'}X\right).
\end{equation}
\end{lem}
\begin{proof}
Use \eqref{eq:complete} with \(v=nm\) and group \(n\) by its
residue \(z\bmod B\). Then \(r_v=[mz]_B\). Disregarding the
factor \(1/(\rho X)\), the result is
\[
 \sum_{m\le2M}\sum_{z\bmod B}\gamma_m\one_{\A(B)}(r_v)
 \sum_{\substack{n\le N,\ [n]_B=z\\m\in I_n}}\alpha_n
 \sum_{a\in\U}s_Y(a/Y)e(-anm/X)e(ar_v/X).
\]
Separate the final phase by
\[
 e(xy)=1+2\pi i\int_0^1 x e(xt)\one_{t<y}\,\dd t,\qquad
                   x=a/Y,\quad y=r_v/B .
\]
For the constant and each integrand the extra weights on \(a\)
and on \((m,z)\) have modulus at most one. Apply Cauchy--Schwarz
in \((m,z)\) and then the triangle inequality for the integral.
The first squared norm is at most
\[
 \sum_{m\le2M}\sum_{z\bmod B}\one_{\A(B)}([mz]_B)
       \le \rho B\sum_{m\le2M}(m,B)\le 2M\rho B\tau(B).
\]
Indeed each image has at most \((m,B)\) preimages and
\((m,B)=\sum_{l\mid(m,B)}\varphi(l)\). In the other norm sum over
all \(m,z\), expand, and use the geometric sum over \(I_n\cap I_{n'}\).
The \(z\)-sum forces \(n\equiv n'\pmod B\), and the geometric sum
is \(\ll M K_M((na-n'a')/X)\). Finally
\(M^2\rho B/(\rho X)^2=1/(\rho NJ)\).
\end{proof}

We next state precisely a restriction on the sets to which we
apply \eqref{eq:cs}. Fix \(\lambda=0.001\). We require
\begin{equation}\label{eq:survive}
        F_R(a/R)\ge R^{-g}
     \quad(a\in\U,\quad X^\lambda\le R\le Y,\ R=b^i).
\end{equation}
The construction in Section~\ref{sec:stopping} enforces this only
on surviving sets. It uses \eqref{eq:small} at each of the previous
scales, so no simultaneous independence of these tests is assumed.

\begin{lem}[Local mass]\label{lem:local}
For a set satisfying \eqref{eq:survive}, \(W_B(\U)\ll Y^g\) if
\(Y\ge X^\lambda\). For \(1\le D\le 2Y\) let
\[
 C_D=\sum_{\substack{a,a'\in\U\\|a-a'|\le 2D}}F(a)F(a').
\]
Then
\begin{equation}\label{eq:local}
 C_D\ll D V_B(\U),\qquad
 C_D\ll Y^t D^{2g-t}\,X^{2\lambda(\beta-g)_+},
\end{equation}
where \(x_+=\max(x,0)\).
\end{lem}
\begin{proof}
At every retained scale \(R\), the sum of \(F_R(l/R)\) over
residues with \(F_R(l/R)\ge R^{-g}\) is at most
\[
 R^{(p_0-1)g}\sum_{l<R} U_R(l)^{p_0}\ll R^g
\]
by \eqref{eq:moment}. This proves the first assertion at \(R=Y\).
The first pair bound follows from \(2xy\le x^2+y^2\).
For the second choose a power \(R\asymp D\), \(R\le Y\), and write
\(a=iR+l\), \(0\le l<R\). Then
\[
       F(a)\le U_{Y/R}(i)\, F_R(l/R).
\]
The mass of a block is at most
\(O(U_{Y/R}(i) R^g X^{\lambda(\beta-g)_+})\), using the ordinary
first moment when \(R<X^\lambda\). Each block meets \(O(1)\)
neighbours under the distance condition. Sum the squares of these
block bounds and apply \eqref{eq:second}.
\end{proof}

\section{Counting the pairs}\label{sec:pairs}

This section separates the rational approximation of the difference
\(a-a'\) from the rational approximation of \(a'\) itself. We work
with \(Y\ge M\), \(J\ge1\), \(B\gg X^r\) and
\(\U\cap\PP_B=\varnothing\). For fixed \(a,a'\) write
\(d_1=a-a'\), and let \(v=(n-n')/B\). The phase is
\eqref{eq:phase}. We use powers of two \(1\le E\le2M\) to bound
\[
 K_M(x)\ll\sum_E E^{-1}\one_{\norm{x}\le E/M}.
\]
For each \(d_1\), Dirichlet approximation gives relatively prime
\(j,q\), where \(1\le q\le\lceil M\rceil\), such that
\begin{equation}\label{eq:dir}
       d_1/X=j/q+\xi,\qquad |\xi|\le1/(qM).
\end{equation}
Allow \(j\) to be negative. Choose a power of two \(D\) so that
\(D\le\max(E,X|\xi|)<2D\).

\begin{lem}[Counting in the long variable]\label{lem:n}
For fixed \(v\), put
\[
 A_v=\frac{1}{NE}\#\{1\le n\le N\mid
             \norm{nd_1/X+va'/Y}\le E/M\}.
\]
Then
\begin{equation}\label{eq:n}
            A_v\ll M^{-1}+(qD)^{-1}.
\end{equation}
When \(j=0\), the term \(1/(qD)=1/D\) may be multiplied by
\(\one_{\norm{va'/Y}\le4D/M}\).
\end{lem}
\begin{proof}
A residue \(n\bmod q\) can occur only when \(nj/q+va'/Y\)
is within \((E+X|\xi|)/M\) of an integer. If \(X|\xi|\le E\),
there are \(O(1+qE/M)\) residues with \(O(N/q)\) integers in
each, since \(q\le\lceil M\rceil\le 2N\). This gives \eqref{eq:n}.

If \(X|\xi|>E\), there are \(O(1+qD/M)\) pairs consisting of a
residue and an integer that can be approached. Indeed the reduced
points \(nj/q\), taken modulo one, form a grid of mesh \(1/q\),
and allowing integer translates counts the grid points in a real
interval of length \(O(D/M)\). For each such pair \(n\xi\) has
step of modulus \(q|\xi|\) as \(n\) runs in the residue class.
There are \(O(1+NE/(qD))\) possibilities. On dividing the product
of these bounds by \(NE\) we obtain
\[
 \ll \frac1{NE}+\frac{qD}{XE}+\frac1{qD}+\frac1M
             \ll \frac1M+\frac1{qD},
\]
since \(qD\le X/M=N\) in this case. If \(j=0\) then \(q=1\)
and any point counted requires
\(\norm{va'/Y}\le(E+|d_1|)/M\le4D/M\).
\end{proof}

\begin{lem}[Counting in the difference variable]\label{lem:v}
If \(a'\notin\PP_B\), then
\begin{equation}\label{eq:v}
 \frac1J\#\{v\in\Z\mid |v|\le J,\ \norm{va'/Y}\le4D/M\}
 \ll \frac1J+\min\left(1,\frac1{Q_*}+\frac D{Z_*}\right).
\end{equation}
\end{lem}
\begin{proof}
Put \(R=\lceil Y/Z_*\rceil\). Choose a reduced approximation
\(|a'/Y-l/q'|\le1/(q'R)\), \(q'\le R\). Since
\(Y\norm{q'a'/Y}\le Z_*\), the exclusion gives \(q'>Q_*\).
Each block of \(q'\) successive \(v\)'s gives points within
\(1/R\le1/q'\) of a translated complete grid. Its contribution
is \(O(1+q'D/M)\). The normalised count is therefore
\[
 \ll J^{-1}+(q')^{-1}+D/M+q'D/(MJ).
\]
We have \(MJ=Y\), \(q'\le2Y/Z_*\), \(M>Z_*\).
The trivial bound is \(O(1)\), giving the result. We keep \(1/J\)
separate, since \(J\) may be smaller than \(Q_*\).
\end{proof}

\begin{prop}[Bound for a complete set of lifts]\label{prop:lift}
Under \eqref{eq:survive} and the hypotheses of this section let
\(W_1=W_B(\U)\) and \(V_1=V_B(\U)\). Then
\begin{equation}\label{eq:lift}
 |\Sigma_B(\U)|^2\ll L^6\left\{
 \frac{W_1^2}{\rho M}+\frac{W_1 B^{\beta-1}}{\rho}
           +\frac{V_1}{\rho J}+X^{-0.0008}\right\}.
\end{equation}
\end{prop}

\begin{proof}
In \eqref{eq:cs} set \(n'=n-Bv\), \(|v|\le J\). Drop the
restriction \(1\le n-Bv\le N\) in the upper bound. For each \(E\)
the normalised count is bounded by \(J^{-1}\sum_{|v|\le J}A_v\).
The contribution of \(1/M\) in Lemma~\ref{lem:n} gives the first
term of \eqref{eq:lift}. We treat the remaining terms according to
the numerator in \eqref{eq:dir}.

\blocktitle{Nonzero numerator}
If \(j\ne0\), then \(1\le |j|\le q/B+1/M\) since
\(|d_1|<Y\). In particular \(q\gg B\). We may restrict to
\(qD<M\), since otherwise \(1/(qD)\le1/M\).
Group \(q\asymp Q\) dyadically. For fixed \(a'\), the candidates
for \(a\) lie within \(2D\) of the real centres
\[
                         a'+Xj/q .
\]
These have spacing \(\gg X/Q^2\) before reduction modulo \(Y\).
Only centres in \([-2D,Y+2D]\) matter. Split this interval into
a bounded number of pieces of length at most \(Y/2\), so spacing
persists on the circle after division by \(Y\). Here \(D\le M\le Y\).
Apply Lemma~\ref{lem:space} with \(V\asymp Q^2/B\). Since
\(Q^2 D\ll M^2\le X\), it gives
\[
 \sum_{\text{candidate }a} F(a)
             \ll (Q^2D/B)^\beta .
\]
Thus the contribution for this group, before logarithmic factors, is
\[
 \ll \rho^{-1} W_1 B^{-\beta} Q^{2\beta-1}D^{\beta-1}
 \ll \rho^{-1} W_1 B^{\beta-1}.
\]
In particular the second term in \eqref{eq:lift} involves one power
of \(W_1\). Using the pointwise inequality \(1/q\ll1/B\) for
every pair separately would have cost two powers.

\blocktitle{Zero numerator}
Here \(q=1\) and \(|a-a'|\le2D\). Since \(E\le2M\le2Y\), we have \(D\le 2Y\). Use Lemma~\ref{lem:v} in
Lemma~\ref{lem:n}. The \(1/J\) contribution is
\(\ll C_D/(\rho JD)\ll V_1/(\rho J)\) by \eqref{eq:local}.
For the other part put \(\chi=1-2g+t\). Since
\(\rho^{-1}Y^t\le X^t\), the remaining expression is
\begin{align*}
 &\ll X^{t+2\lambda(\beta-g)_+} D^{-\chi}
                 \min(1,X^{-h_0}+D X^{-z_0})\\
 &\ll X^{2\lambda(\beta-g)_+}
                 \{ X^{t-h_0}+X^{t-z_0\chi}\}.
\end{align*}
Indeed \(0<\chi<1\) and the contribution of the term with \(D\)
is maximal at \(D=X^{z_0}\). In every row of Table~\ref{tab:params},
\(h_0-t\ge0.002\), \(z_0\chi-t\ge0.00109\) and
\(2\lambda(\beta-g)_+\le0.000064\). Both powers save more than
\(0.0008\). Finally the choices of \(E,D,Q\) cost \(O(L^3)\) and
\(\tau(B)\ll L^2\) since \(b\) has at most two distinct prime factors.
This proves \eqref{eq:lift}.
\end{proof}

\section{Choosing the block length}\label{sec:stopping}

We give the selection rule explicitly. It will be applied in order of
increasing \(Y\), or equivalently decreasing \(B\). Use
\begin{equation}\label{eq:step}
 \epsilon_1=0.0005,\qquad w=0.0001,\qquad
 j_0=\frac{t(1-\mu_0)+\epsilon_1}{1+t},\qquad j_1=t+\epsilon_1 .
\end{equation}
Choose a mesh of real \(y\)'s, including the three displayed endpoints,
on the two intervals
\[
 [\mu_0+j_0,\ \mu_0+j_1],\qquad [\mu_0+j_1,\ 1-r],
\]
with successive distances at most \(w\). For example split each
interval into equal parts numbering the ceiling of its length
divided by \(w\). Take \(Y=b^{\lceil ky\rceil}\), \(B=X/Y\).
Then \(Y\asymp X^y,\ B\asymp X^s,\ J\asymp X^j\), where
\[
                 s=1-y,\quad j=y-\mu_0,\quad
                 E_y=j-ts-\epsilon_1.
\]
We have \(E_{\mu_0+j_0}=0\). The last \(B\) equals \(B_*\) in
Lemma~\ref{lem:last}. Rounding changes bounds only by constants.
The number of mesh points is bounded independently of \(k\).
For sufficiently large \(k\) these powers are distinct, since the
two interval lengths are bounded below uniformly in each row.

\subsection{Removing the small coefficients.}
Visit \emph{every} power \(R\) of \(b\) from \(X^\lambda\) through
the last \(Y\), in increasing order. At \(R\) discard the remaining
frequencies for which \(F_R(h/R)<R^{-g}\). When \(R=Y\) is a mesh
point, perform the stopping test below immediately after the discard.
All previous decisions were made modulo divisors of \(R\). Thus the
discard at \(R\) consists of complete lifts from some subset of
residues modulo \(R\). Lemma~\ref{lem:small} bounds its contribution
without the weight \(1-\omega\) by
\[
                  \ll_\eps X^\eps R^{-\eta_0/2}.
\]
The removed major-arc contribution is
\(O(P^3 R^{-g})\), since \(F_X(h/X)\le F_R(h/R)\) and
\(|T(h)|\le2X\). Choose \(\eps<\lambda\eta_0/4\).
There are \(O(L)\) such tests, so the total cost saves a fixed
power of \(X\). Every surviving set at a mesh point satisfies
\eqref{eq:survive}.

\subsection{Stopping on the first interval.}
At a mesh point \(y<\mu_0+j_1\), retain for later consideration
all projected residues in \(\PP_B\). Among the remaining residues
outside \(\PP_B\) stop on precisely those satisfying
\begin{equation}\label{eq:stop}
                F(a)\le X^{-g_1 y+E_y/(2-p)} .
\end{equation}
The stopped set \(\U\) is treated by \eqref{eq:lift}. Its full
lifts have \(\omega=0\), as they lie outside \(\HH_B\). By
\eqref{eq:moment},
\[
 V_B(\U)\le X^{-(2-p)g_1 y+E_y}
                       \sum_{a<Y} F(a)^p\ll X^{E_y},
 \qquad \frac{V_B(\U)}{\rho J}\ll X^{-\epsilon_1}.
\]
On the other hand the exceptional residues outside \(\PP_B\) that
are continued have mass
\begin{equation}\label{eq:continue}
 \sum_{F(a)> X^{-g_1 y+E_y/(2-p)}}F(a)
       \ll X^{g_1 y-\xi E_y},\qquad \xi=\frac{p-1}{2-p}.
\end{equation}
This follows by using \(F\le F^p T^{1-p}\) when \(F>T>0\).
The two opposite inequalities in \eqref{eq:stop} and
\eqref{eq:continue} are used for different sets.

\subsection{Stopping on the second interval.}
At \(y\ge\mu_0+j_1\) stop on every surviving residue outside
\(\PP_B\). Now \eqref{eq:second} gives
\[
 \frac{V_B(\U)}{\rho J}\ll X^{t-j}\le X^{-\epsilon_1}.
\]
In particular the final unprocessed frequencies lie in
\(\HH_{B_*}\). They may be estimated in absolute value by
Lemma~\ref{lem:last}. The weight \(1-\omega\) is nonnegative, so
that lemma also bounds an arbitrary subset of \(\HH_{B_*}\).

\subsection{The two first-moment terms.}
For consecutive powers \(Y',Y\) on the mesh with \(Y'<Y\), lifting
any subset from \(Y'\) to \(Y\) multiplies its mass by at most
\(O((Y/Y')^\beta)\). Indeed, writing \(R=Y/Y'\), \(a=a'+iY'\),
we have
\[
 F_Y(a/Y)=F_R((i+a'/Y')/R)F_{Y'}(a'/Y').
\]
Sum the first factor by the cell bound. The lifting cost is at most
\(O(X^{\beta w})\). Intervening deletions can only reduce the mass.

Let \(W_B(\U)\ll L^3 X^u\). For the first two terms of
\eqref{eq:lift} to save powers, it is sufficient that
\begin{equation}\label{eq:twoineq}
              2u+ts<\mu_0,\qquad u<(1-\beta-t)s
\end{equation}
where we have used \(\delta<t\).
At the first mesh point, \(u=g y\) is admissible by
Lemma~\ref{lem:local}. For subsequent points each stopped set comes
from two possible sources at the preceding point. We bound the two
masses separately and add them.

For a preceding point \(y'\) on the first interval which continued
large coefficients, \eqref{eq:continue} allows
\(u=g_1 y'-\xi E_{y'}+\beta w\).
Putting \(s'=1-y'\), it suffices that
\begin{equation}\label{eq:affine}
  2u+ts'<\mu_0,\qquad u<(1-\beta-t)(s'-w).
\end{equation}
These inequalities include the first mesh point since \(g\le g_1\)
and \(E_{\mu_0+j_0}=0\). They are affine in \((\mu_0,j')\), where
\(j'=y'-\mu_0\) lies between the two affine functions \(j_0,j_1\)
of \(\mu_0\). Checking the two ends of the \(\mu_0\)-interval at
\(j'=j_0,j_1\) suffices.

For the other source, the preceding projection \(\PP_{X/Y'}\),
use \eqref{eq:pmass}. In the first case there take \(u=\beta z_0+\beta w\)
and \(s_{\min}=r\). In the second take
\(u=\beta(z_0+h_0)+\beta w\) and \(s_{\min}=1-z_0-3h_0-w\).
Indeed \(Y'< b^8 Z_* Q_*^3\) gives
\(B\gg_b X^{1-z_0-3h_0-w}\). Writing \(m_0\) for the lower endpoint
of the current row of Table~\ref{tab:params}, it suffices to check
\begin{equation}\label{eq:projcheck}
       2u+t(1-m_0)<m_0,\qquad u<(1-\beta-t)s_{\min}.
\end{equation}
All the tests \eqref{eq:affine} and \eqref{eq:projcheck} have a
margin greater than \(0.001\), as detailed in Appendix~\ref{app:numeric}.

\begin{proof}[Conclusion of Proposition~\ref{prop:II}]
At each test the surviving frequencies are unions of complete lifts
at the current scale. A discarded or stopped frequency is removed
from all later tests. The small coefficients cost a power saving,
and every stopped set satisfies \eqref{eq:lift} with all three
variable terms \(O(L^6 X^{-0.0005})\) or smaller, by the estimates
above. The remaining set satisfies \eqref{eq:last}. Summing proves
\eqref{eq:II}.
\end{proof}

\section{Where the prime argument stops}\label{sec:limit}

Can a change of moment alone give the missing rows of
Table~1? We answer this question for the two initial tests in
Section~\ref{sec:stopping}. Define
\[
 H_j(v)=\sum_{a<b^j} F_{b^j}(a/b^j)^v,\qquad
 G(v)=\limsup_{j\longrightarrow\infty}\frac{\log H_j(v)}{j\log b},
 \qquad 1\le v\le2 ,
\]
where the sum includes \(a=0\). Discrete Parseval gives
\(H_j(2)=b^{j\delta}\), so \(G(v)\ge\delta\).
To discard the coefficients below \(R^{-g}\) by bounding their
second moment by \(R^{-(2-v)g}H_{\log_b R}(v)\), we need at least
\begin{equation}\label{eq:need}
                        g\ge G(v)/(2-v),\qquad v<2 .
\end{equation}
In particular this is necessary if one uses cell maxima as in
Lemma~\ref{lem:mom}.

At the first mesh point the two tests based on
\(W_1\ll Y^g\) and \(V_1\ll1\), with \(Y\asymp X^y\), require
\begin{equation}\label{eq:start}
   2gy+\delta(1-y)<\mu_0,\qquad y-\mu_0>\delta(1-y).
\end{equation}
We have allowed the exact exponent \(\delta\) and dropped the
prescribed safety margins. Since \(2g>\delta\), the first left
side is increasing in \(y\). Substituting the lower endpoint
\((\mu_0+\delta)/(1+\delta)\) gives the necessary condition
\begin{equation}\label{eq:barrier}
 g<\frac{\mu_0(1+2\delta)-\delta}{2(\mu_0+\delta)}
             \le \frac1{2+4\delta}.
\end{equation}
The last inequality uses \(\mu_0\le1/2\) and monotonicity.

\begin{prop}\label{prop:dead}
For \(b=6\), \(1\le d\le4\), and for \(b=5\), \(0\le d\le4\),
there is no \(1\le v<2\) for which \eqref{eq:need} and
\eqref{eq:barrier} are compatible.
\end{prop}

\begin{proof}
Put \(r_0=49/40\), \(h_1=1/40\). The matrix comparisons in
Appendix~\ref{app:numeric} give, for each row below,
\[
   G(r_0-h_1)<a,\qquad G(r_0)>v_0,\qquad G(r_0+h_1)<c_1 .
\]
Set \(C_*=0.416\) in base six and \(C_*=0.392\) in base five.
They exceed \(1/(2+4\delta)\) since \(\delta>0.101\) and
\(\delta>0.138\), respectively.

\begin{center}
\refstepcounter{table}\label{tab:bar}
\begingroup\small
\begin{tabular}{@{}ccrrr@{}}
\toprule
 \(b\)&\(d\) &\(a\)&\(v_0\)&\(c_1\)\\
\midrule
6&\(1,4\)& .33756 & .32722 & .31712\\
6&\(2,3\)& .34377 & .33320 & .32288\\
5&\(0,4\)& .34514 & .33643 & .32801\\
5&\(1,3\)& .38826 & .37799 & .36801\\
5&\(2\)& .36581 & .35660 & .34770\\
\bottomrule
\end{tabular}\par\smallskip
Table \thetable. Bounds at the three orders \(6/5,49/40,5/4\).
\endgroup
\end{center}

By H\"older's inequality, \(\log H_j(v)/(j\log b)\) is convex in
\(v\), and taking upper limits in the convexity inequality shows
the same for \(G\). Extend the right secant to the left and the
left secant to the right. This gives
\[
 G(v)\ge
 \begin{cases}
 v_0+(r_0-v)(v_0-c_1)/h_1& (1\le v\le r_0),\\
 v_0+(v-r_0)(v_0-a)/h_1 & (r_0\le v\le2).
 \end{cases}
\]
Each affine function exceeds \(C_*(2-v)\) on its interval. It
suffices to check the three endpoints, namely
\[
        10v_0-9c_1>C_*,\qquad v_0>31C_*/40,\qquad
        32v_0-31a>0 .
\]
All three follow by direct substitution in Table~\ref{tab:bar}.
This proves the proposition.
\end{proof}

For example, even in the closest row, \(b=6\) and \(d=1,4\),
the bound at \(v=1\) obtained from the secant is \(0.41812\).
Thus simply refining a numerical search over the moment order
cannot make the two tests compatible. An estimate for the first
moment of the particular stopped set, or cancellation in the
\(1/M\) contribution in Lemma~\ref{lem:n}, could change the tests.
The proposition places no restriction on the true number of
primes. We stop the descent at base five, the first base in
which this obstruction applies to every digit.

\section{Comparison with the prime counts}\label{sec:experiments}

For a finite check use the ratio
\[
            R_{b,d}(k)=\frac{\word(b^k)\,k\log b}{\kap(b-1)^k}.
\]
It is natural to compare this with one even in the cases where we
have no asymptotic formula. Table~\ref{tab:ratios} gives the result
at the largest tested length for each base. The input is the
fixed-length count. In particular, at \(8^9=134\,217\,728\) there
are \(3\,055\,276\) primes whose ordinary octal expansion omits
zero. Only \(2\,560\,238\) of these have nine digits, and we use
the latter in the ratio.

\begin{center}
\refstepcounter{table}\label{tab:ratios}
\begingroup\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}crrrrrrrrr@{}}
\toprule
\(b\)&\(k\)&\(d=0\)&1&2&3&4&5&6&7\\
\midrule
8&9&1.039&1.053&1.059&1.062&1.065&1.067&1.070&1.071\\
7&9&1.040&1.057&1.064&1.069&1.074&1.079&1.080&\\
6&10&1.035&1.056&1.066&1.073&1.079&1.082&&\\
5&11&1.033&1.060&1.072&1.081&1.091&&&\\
\bottomrule
\end{tabular}\par\smallskip
Table \thetable. Values of \(R_{b,d}(k)\), rounded to three decimals.
\endgroup
\end{center}

For example, omitting \(1\) in base six gives \(345\,466\) primes
below \(6^{10}\), whereas omitting \(4\) gives \(705\,380\).
The digit reflection preserves the Fourier moduli. It does not
preserve admissibility of the units digit for a prime. The factor
two in \eqref{eq:kappa} explains most of the difference.

At these lengths the ratios in the nine unresolved cases are
comparable to those in the other seventeen cases. A finite count
by itself would give little indication where the proof encounters
an obstruction. In particular, it would not justify extending
\eqref{eq:prime} to the last two rows of Table~1.

\blocktitle{Independent counts}
The first computation sieves the integers below \(b^{k_{\max}}\)
and records which digits occur in each prime by successive division
by \(b\). The second generates all admissible words in two blocks,
combines the two blocks and checks primality by a separate sieve of
the odd integers, accounting for \(2\) separately. The resulting
counts agree for every length and omission. The \(250\) ordinary
counts and \(39\) fixed-length counts for zero are given in
Appendix~\ref{app:counts}.

\clearpage
\appendix
\section{Integer certificates}\label{app:numeric}

The comparisons for the digital moments, the exponents and the sieve
use rational arithmetic. We give the construction of the matrices
and the resulting integers so that the precision of the comparisons
can be checked independently of any floating-point library.

\subsection{Enclosing the mask.}
Set \(S=10^9\), \(n_*=bm_*\) and choose
\[
\begin{array}{c|rrrr}
 b&8&7&6&5\\ \hline
 m_*&8^4&2\cdot7^4&4\cdot6^5&5^6 .
\end{array}
\]
Multiplying the digit sum by a unit complex number gives
\[
 g_d(x)=\frac1{b-1}\sum_{\substack{0\le j<b\\j\ne d}}
            e\big((j-(b-1)/2)x\big),\qquad |g_d(x)|=f(x).
\]
Each component has second derivative bounded by \(49\pi^2<512\).
On an interval of length \(1/n_*\), linear interpolation in either
component therefore has error at most \(64/n_*^2\).

Tabulate the cosine at \(\pi i/(2n_*)\), \(0\le i\le n_*\),
extend to the four quadrants by symmetry, and use the complementary
angle for the sine. At \(x=l/n_*\) the integer index for the
\(j\)-th cosine is \(2(2j-b+1)l\) modulo \(4n_*\).
For the tabulation replace \(\pi\) by \(31415926536/10^{10}\).
The error is less than \(1/S\), by
\[
 \pi=16\arctan(1/5)-4\arctan(1/239)
\]
and the alternating series through twelve terms with the first
omitted term as the error bound. In the cosine polynomial of degree
fourteen, multiply each term by \(S\) and round its absolute value
down, preserving the sign. Apart from the constant, this costs
less than seven units. The Taylor remainder costs less than one
unit since \(S(8/5)^{16}<16!\). The angle error also costs less
than one unit.

For each component of \(Sg_d\) take the range between the two
computed endpoint values and enlarge it at both ends by
\(10+\lceil64S/n_*^2\rceil\). The computation keeps a common
denominator \(b-1\). Round the nearest and farthest distances of
this rectangle from the origin down and up to integers, respectively,
capping the upper value at \(S\). This yields bounds for \(Sf\)
on the entire closed interval. For a rational \(v=a/c_2\ge1\)
and an endpoint bound \(w\) the lower rounded value of
\(S(w/S)^v\) is the largest integer \(z\) with
\[
                 z^{c_2}S^{a-c_2}\le w^a.
\]
Use the next integer for an upper bound unless equality holds.

\subsection{Matrix comparison.}
Let \(w_l\) be the resulting lower or upper bound on \(Sf^v\)
on interval \(l\). With indices starting at zero define
\[
       (Cu)_i=\sum_{a=0}^{b-1}
          w_{am_*+i}\,u_{\lfloor(am_*+i)/b\rfloor},\qquad
       u_*=C^7\one .
\]
Every coordinate of \(u_*\) is positive in the calculations below.
With upper weights put \(L_v^+=\max_i\lceil(Cu_*)_i/(u_*)_i\rceil\).
With lower weights put \(L_v^-=\min_i\lfloor(Cu_*)_i/(u_*)_i\rfloor\).
Thus \(L_v^+/S\) is admissible for \(\lambda\) in the proof of
Lemma~\ref{lem:mom}. With the lower matrix the same path comparison
in the reverse direction, at the single point \(x=0\), gives
\[
 H_j(v)\ge S^{-j}(C^j\one)_0\ge
             \frac{\min_i(u_*)_i}{\max_i(u_*)_i}\,(L_v^-/S)^j .
\]
For a target exponent \(u/v_1\), compare \((L_v^\pm)^{v_1}\) with
\(S^{v_1}b^u\) by integer powers. The following tables report the
integers before division by \(S\). Reflections have identical entries.

\begin{center}
\refstepcounter{table}\label{tab:pass}
\begingroup\small
\begin{tabular}{@{}ccrrc@{}}
\toprule
 \(b\)& \(d\)& \(L_1^+\)& \(L_{4/3}^+\)& \(\beta\)\\
\midrule
8&\(0,7\)&2014328910&1541869149&.383\\
8&\(1,6\)&2162516401&1602046593&.383\\
8&\(2,5\)&2213477003&1624464690&.383\\
8&\(3,4\)&2214120771&1625283557&.383\\
\addlinespace[3pt]
7&\(0,6\)&1999059481&1562340990&.357\\
7&\(1,5\)&2147154187&1627906184&.400\\
7&\(2,4\)&2174921126&1643649163&.400\\
7&\(3\)&2090290107&1612351252&.400\\
\addlinespace[3pt]
6&\(0,5\)&1982554957&1588023546&.383\\
\bottomrule
\end{tabular}\par\smallskip
Table \thetable. Upper comparisons for Table~\ref{tab:params}.
In the last row \(L_{5/4}^+=1669293331\).
\endgroup
\end{center}

\begin{center}
\refstepcounter{table}\label{tab:fail}
\begingroup\small
\begin{tabular}{@{}ccrrrr@{}}
\toprule
 \(b\)& \(d\)&\(L_1^+\)& \(L_{6/5}^+\)& \(L_{49/40}^-\)& \(L_{5/4}^+\)\\
\midrule
6&\(1,4\)&2145584892&1830913735&1797328163&1765090392\\
6&\(2,3\)&2175855406&1851393849&1816686860&1783385813\\
\addlinespace[3pt]
5&\(0,4\)&1965900522&1742767535&1718523597&1695379476\\
5&\(1,3\)&2145991449&1868017994&1837422652&1808122659\\
5&\(2\)&2041037027&1801723518&1775222376&1749974730\\
\bottomrule
\end{tabular}\par\smallskip
Table \thetable. Comparisons for Table~\ref{tab:bar}. Here \(\beta=0.475\).
\endgroup
\end{center}

To illustrate the precision needed, the base-six comparison at
\(5/4\) has target exponent \(0.382(2-5/4)=573/2000\).
The exact test reads
\[
          1669293331^{2000} < 10^{18000}\,6^{573}.
\]
For the first row of Table~\ref{tab:fail} the lower test is
\(1797328163^{50000}>10^{450000}\,6^{16361}\).
The other \(37\) tests use the same rule.

\clearpage
\subsection{Margins in the Type II estimate.}
Write \(m_0,m_1\) for the two endpoints of the \(\mu_0\) interval
of a row. For each inequality define the margin as the larger side
required by that inequality minus the smaller side. We list the
following four quantities, rounding down to six places.
\begin{align*}
 \Delta_1&=z_0(1-2g+t)-t,\\
 \Delta_2&=\min\{m_0-2\beta(r+z_0),\ 1-(1+2\beta)(r+z_0)\},\\
 \Delta_3&=\min\{\mbox{four margins from \eqref{eq:projcheck}}\},\\
 \Delta_4&=\min\{\mbox{eight margins from \eqref{eq:affine}}\}.
\end{align*}
For \(\Delta_3\) use both choices of \((u,s_{\min})\).
For \(\Delta_4\) take \(\mu_0=m_0,m_1\) and \(j'=j_0,j_1\)
at each endpoint, recomputing \(j_0\) from \eqref{eq:step}.

\begin{center}
\refstepcounter{table}\label{tab:gaps}
\begingroup\small
\begin{tabular}{@{}lcrrrr@{}}
\toprule
Case&\(\mu_0\)& \(\Delta_1\)&\(\Delta_2\)&\(\Delta_3\)&\(\Delta_4\)\\
\midrule
8 all &\([.308,.500]\)&.002155&.055220&.009146&.019524\\
7 ends &\([.320,.500]\)&.002290&.055106&.014717&.013720\\
7 inner &\([.413,.500]\)&.001120&.037000&.005160&.018356\\
6 ends &\([.413,.450]\)&.001090&.003956&.001081&.001249\\
6 ends &\([.450,.500]\)&.001090&.040956&.001081&.001580\\
\bottomrule
\end{tabular}\par\smallskip
Table \thetable. Lower bounds for the four margins.
\endgroup
\end{center}

\subsection{Cost of the discarded sieve terms.}
With \(w=0.243/120\), iterate \(0\le j\le i<120\), taking
\(x=0.171+iw\), \(y=0.171+jw\). Skip the box if both
\(x+y\ge0.414\) and \(x+y+2w\le0.586\). For each of \(l=1,2,3\)
with \(ly<1-x-y\), add the rational summand in \eqref{eq:boxes}
to a separate accumulator. Rounding each total up to a multiple of
\(10^{-6}\) gives the combined bound
\[
             0.623922+0.116201+0.061989=0.802112<0.81.
\]

\subsection{Checks on the frequency sums.}
As a separate diagnostic we used \(X=b^3\), \(B=b,b^2\) and
every \(d\), \(0\le v<X\), \(0\le a<X/B\) in \eqref{eq:complete}.
The two sides were computed by direct complex summation over the
words. In \(502\,550\) comparisons the largest observed absolute
difference was less than \(5\cdot10^{-15}\). Floating-point
calculations play no role in the inequalities above.

For \(X=b^5\) we also tested \eqref{eq:proj} at every power
\(Y=b,\ldots,b^5\), using \((Q_*,Z_*)=(2,2),(3,5),(6,8),(7,12)\).
At each step the new exceptional set was contained in the old one,
and the difference consisted of complete lifts from the new modulus.

\blocktitle{Reproduction}
Run \texttt{python3 verify-small-bases.py} with Python 3.9 or later
and assertions enabled. Only the standard library is needed.
The option \texttt{--quick} skips the large prime counts.
The program is also embedded in the editable source. To print it,
change \verb|\printprogramfalse| to \verb|\printprogramtrue|
in the preamble.

\clearpage
\section{Prime counts for each omitted digit}\label{app:counts}

Each row counts primes \(p<b^k\). The column \(Z_k=\Pi_{b,0}(b^k)\)
requires exactly \(k\) digits, none of them zero. Each column headed
by \(d\) counts primes with an ordinary expansion omitting \(d\),
allowing all shorter lengths. Thus column \(0\) is the cumulative
sum of \(Z_k\), and column \(d\ne0\) also gives the count for
padded words of length \(k\). Columns may overlap.

\begin{center}
\refstepcounter{table}\label{tab:b8}
\begingroup\small\renewcommand{\arraystretch}{1.13}
\setlength{\tabcolsep}{3.4pt}
\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
\(k\)&\(Z_k\)&\(d=0\)&1&2&3&4&5&6&7\\
\midrule
1&4&4&4&3&3&4&3&4&3\\
2&14&18&14&14&11&17&9&17&12\\
3&69&87&59&75&56&72&56&77&57\\
4&361&448&284&376&280&380&283&395&290\\
5&1948&2396&1515&2079&1552&2081&1565&2107&1579\\
6&11420&13816&8766&11757&8815&11918&8958&12034&8971\\
7&67875&81691&52001&69713&52542&70331&52863&70625&53055\\
8&413347&495038&315318&422554&318671&425627&320428&427425&321508\\
9&2560238&3055276&1946170&2609710&1963309&2625411&1972506&2637339&1980328\\
\bottomrule
\end{tabular}\par\smallskip
Table \thetable. Base eight, through \(k=9\).
\endgroup
\end{center}

\begin{center}
\refstepcounter{table}\label{tab:b7}
\begingroup\small\renewcommand{\arraystretch}{1.13}
\setlength{\tabcolsep}{4.7pt}
\begin{tabular}{@{}rrrrrrrrr@{}}
\toprule
\(k\)&\(Z_k\)&\(d=0\)&1&2&3&4&5&6\\
\midrule
1&3&3&3&2&2&3&2&3\\
2&11&14&10&10&11&12&10&11\\
3&45&59&41&41&41&42&43&46\\
4&209&268&187&195&192&190&185&198\\
5&983&1251&861&875&886&886&896&895\\
6&4959&6210&4214&4283&4303&4302&4392&4398\\
7&25217&31427&21537&21582&21873&21922&22085&22171\\
8&131611&163038&111837&112481&113092&113699&114268&114500\\
9&698086&861124&591482&595015&598259&600913&603745&604368\\
\bottomrule
\end{tabular}\par\smallskip
Table \thetable. Base seven, through \(k=9\).
\endgroup
\end{center}

\blocktitle{Reading the table}
Each prime contributes
once to every column whose digit is absent. For instance,
\(127=(177)_8\) contributes to the columns \(0,2,3,4,5,6\) in
the third row of Table~\ref{tab:b8}. It also contributes to \(Z_3\),
but never to \(Z_4\).

\clearpage
\noindent In base six, precisely two last digits, \(1\) and \(5\),
are coprime to the base. In base five all four nonzero last digits
are coprime to it. The tables include primes dividing the base
whenever their expansion satisfies the digit restriction.

\begin{center}
\refstepcounter{table}\label{tab:b6}
\begingroup\small\renewcommand{\arraystretch}{1.13}
\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
\(k\)&\(Z_k\)&\(d=0\)&1&2&3&4&5\\
\midrule
1&3&3&3&2&2&3&2\\
2&8&11&6&8&8&10&5\\
3&29&40&17&32&34&35&16\\
4&109&149&65&118&123&124&58\\
5&443&592&244&482&495&489&243\\
6&1860&2452&994&1931&2005&1975&997\\
7&7886&10338&4058&8192&8279&8362&4205\\
8&34173&44511&17626&35495&35728&35986&18109\\
9&151218&195729&77505&156299&157365&158127&79422\\
10&677137&872866&345466&697194&701645&705380&353673\\
\bottomrule
\end{tabular}\par\smallskip
Table \thetable. Base six, through \(k=10\).
\endgroup
\end{center}

\begin{center}
\refstepcounter{table}\label{tab:b5}
\begingroup\small\renewcommand{\arraystretch}{1.13}
\setlength{\tabcolsep}{7pt}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
\(k\)&\(Z_k\)&\(d=0\)&1&2&3&4\\
\midrule
1&2&2&2&1&1&2\\
2&6&8&6&4&4&7\\
3&16&24&14&13&14&15\\
4&56&80&46&39&43&48\\
5&177&257&128&139&149&139\\
6&546&803&437&455&460&449\\
7&1896&2699&1473&1525&1564&1538\\
8&6727&9426&5100&5231&5348&5407\\
9&23345&32771&18154&18519&18734&18953\\
10&84533&117304&65146&65824&66729&67203\\
11&305827&423131&235379&238189&240129&242262\\
\bottomrule
\end{tabular}\par\smallskip
Table \thetable. Base five, through \(k=11\).
\endgroup
\end{center}

\blocktitle{Scope of the check}
The largest bounds in these four tables are
\(8^9=134\,217\,728\), \(7^9=40\,353\,607\),
\(6^{10}=60\,466\,176\) and \(5^{11}=48\,828\,125\).
The computations are exhaustive below these bounds.
No assumption on how many subsequent lengths behave similarly
is used in the proofs.

\blocktitle{Checks on the prime decompositions}
With \(X=b^5\), the program also checks \eqref{eq:discard} at every
\(1\le n<X\) in all four bases. It forms \(G\) and \(D\)
directly from the prime divisors of \(n\) and \(n/p\), and compares
their sum with the indicator on the right of \eqref{eq:discard}
before subtraction of \(D\). The \(60\,472\) inputs include \(74\)
discarded contributions with \(pq<W\) and \(951\) with \(pq>X/W\).
For \(b=7,8\) the program checks \eqref{eq:vaughan} at all \(49\,573\)
inputs by comparing the integer coefficients of each \(\log p\).
These tests check the identities before estimating their sums.

\ifprintprogram
\clearpage
\section{Verification program}
\begingroup
\fontsize{9.5}{10.9}\selectfont
% Copy the contents of this verbatim block to verify-small-bases.py.
\begin{verbatim}
"""One missing digit in bases 8, 7, 6 and 5. Standalone Python 3.9+.
Usage: python3 verify-small-bases.py [--quick]
The full mode also sieves primes through 8**9-1 (about 210 MB peak).
Matrix, sieve-loss and exponent decisions use exact integer arithmetic.
"""
from fractions import Fraction as F
from math import isqrt, factorial
S = 10**9
P, DD = 31415926536, 10**10

def atan(q):
    a = sum(F((-1)**i, (2*i+1)*q**(2*i+1)) for i in range(12))
    return a, a + F(1, 25*q**25)

def cosines(n):
    a,b = atan(5)
    c,d = atan(239)
    assert F(P,DD)-F(1,S)<16*a-4*d<16*b-4*c<F(P,DD)+F(1,S)
    assert F(P,2*DD) < F(8,5) and 16*b-4*c < F(22,7)
    assert S*F(8,5)**16 < factorial(16)
    grid = []
    for i in range(n+1):
        v = u = S
        w = 1
        for j in range(1,8):
            u *= (P*i)**2
            w *= (2*n*DD)**2*(2*j-1)*(2*j)
            v += (-1)**j*(u//w)
        grid.append(v)
    def cos(k):
        k %= 4*n
        k = min(k,4*n-k)
        return grid[k] if k<=n else -grid[2*n-k]
    return cos

def masks(b,d,n,cos):
    h = b-1
    pad = h*(10+(64*S+n*n-1)//(n*n))
    x,y = h*S,0
    lo,hi = [],[]
    freqs = [2*(2*j-h) for j in range(b) if j!=d]
    for i in range(1,n+1):
        a = sum(cos(k*i) for k in freqs)
        c = sum(cos(n-k*i) for k in freqs)
        l,r = min(x,a)-pad,max(x,a)+pad
        u,v = min(y,c)-pad,max(y,c)+pad
        lo.append(isqrt(max(0,l,-r)**2+max(0,u,-v)**2)//h)
        m = max(-l,r)**2 + max(-u,v)**2
        hi.append(min(S,1+isqrt(m-1)//h))
        x,y = a,c
    return lo,hi

def powers(values,p,up):
    a,c = p.numerator,p.denominator
    if a==c:
        return values
    # Exact binary search. The trial integers stay between zero and S.
    z = S**(a-c)
    out = []
    for w in values:
        t = w**a
        k = t//z
        lo,hi = 0,S+1
        while hi-lo>1:
            j = (lo+hi)//2
            if j**c <= k:
                lo = j
            else:
                hi = j
        out.append(lo + int(up and lo**c*z < t))
    return out

def matrix(b,weights):
    m = len(weights)//b
    h = [1]*m
    for _ in range(8):
        old,h = h,[0]*m
        for k,w in enumerate(weights):
            h[k%m] += w*old[k//b]
    assert min(old)>0
    return (min(x//y for x,y in zip(h,old)),
            max((x+y-1)//y for x,y in zip(h,old)))

def certificates():
    for b in [8,7,6,5]:
        m = {8:8**4,7:2*7**4,6:4*6**5,5:5**6}[b]
        n = b*m
        cos = cosines(n)
        for d in range((b+1)//2):
            lo,hi = masks(b,d,n,cos)
            if b>=7 or (b==6 and d==0):
                p = F(5,4) if b==6 else F(4,3)
                orders = [(F(1),True),(p,True)]
                if b==6:
                    orders.append((F(4,3),True))
            else:
                orders = [(F(1),True),(F(6,5),True),
                          (F(49,40),False),(F(5,4),True)]
            for p,up in orders:
                w = powers(hi if up else lo,p,up)
                l,h = matrix(b,w)
                L = h if up else l
                yield b,d,p,up,L

# b, mask group, beta, capping gamma, delta upper, denominator, radius,
# min log B, minimum and maximum log M, order of stopping moment,
# normalized growth bound for stopping moment (in thousandths, apart from p).
ROWS = [
    (8,'all',383,351,65,67,185,145,308,500,F(4,3),351),
    (7,'ends',357,345,80,82,211,160,320,500,F(4,3),345),
    (7,'inner',400,384,80,82,260,210,413,500,F(4,3),384),
    (6,'ends-L',383,382,102,104,305,229,413,450,F(5,4),382),
    (6,'ends-R',383,382,102,104,305,229,450,500,F(4,3),388),
]
def parse(row):
    b,name,*v = row
    return [b,name]+[a if i==8 else F(a,1000) for i,a in enumerate(v)]
def margins():
    ep=F('.0005')
    step=F('.0001')
    for row in ROWS:
        b,group,beta,g,t,h,z,r,m0,m1,p,g1=parse(row)
        a=(p-1)/(2-p)
        assert (b-1)**t.denominator > b**(t.denominator-t.numerator)
        assert 2*t<beta< F(1,2) and h>t and z>h and m0>z+h
        assert F('.5')+t+ep < 1-r and z+3*h+r<1
        # projected masses and full-fibre variation
        gaps=[z*(1-2*g+t)-t,m0-2*beta*(r+z),1-(1+2*beta)*(r+z)]
        for low,w in [(r,beta*z),(1-z-3*h-step,beta*(z+h))]:
            gaps.extend((m0-t*(1-m0)-2*(w+beta*step),
                         (1-beta-t)*low-w-beta*step))
        for m in [m0,m1]:
            for j in [(t*(1-m)+ep)/(1+t),t+ep]:
                y=m+j
                s=1-y
                E=j-t*s-ep
                w=g1*y-a*E+beta*step
                gaps.extend([m-t*s-2*w,(1-t-beta)*(s-step)-w])
                assert y>=m and s>r
        print(b,group,*[round(float(x),7) for x in gaps])
        assert min(gaps)>F('.001')
        assert h-t>=F('.002') and gaps[0]>=F('.00109')
        assert F('.002')*max(0,beta-g)<=F('.000064')
        assert g<=g1 and 0<1-2*g+t<1
        if group in ('all','ends'):
            assert 2*m0<1-beta
        else:
            assert m0>=F('.413') and F('.414')<1-beta
    from math import gcd
    expected={8: [F(8,7), F(6,7)]*4, 7:[F(7,6)]+[F(35,36)]*6,
              6: [F(6,5),F(3,5),F(6,5),F(6,5),F(6,5),F(3,5)],
              5: [F(5,4)]+[F(15,16)]*4}
    for b,values in expected.items():
        phi=sum(gcd(i,b)==1 for i in range(b))
        for d,target in enumerate(values):
            a=sum(gcd(i,b)==1 and i!=d for i in range(b))
            assert F(a*b,phi*(b-1))==target
    print('All 26 last-digit factors agree.')

# The five rows where the present prime comparison stops.
# Each triple is an upper, lower, upper exponent in units of 1/100000.
BARRIER = {(6,1):(33756,32722,31712), (6,2):(34377,33320,32288),
           (5,0):(34514,33643,32801), (5,1):(38826,37799,36801),
           (5,2):(36581,35660,34770)}

def check_moments():
    from math import log
    totals = {}
    for b,d,p,up,L in certificates():
        if p == 1:
            limit = F(475,1000)
            if (b,d) not in BARRIER:
                limit=F(383 if b!=7 else (357 if d==0 else 400),1000)
        elif (b,d) in BARRIER:
            i = (F(6,5),F(49,40),F(5,4)).index(p)
            limit = F(BARRIER[b,d][i],100000)
        else:
            g = {8:351,7:345 if d==0 else 384,
                 6:382 if p==F(5,4) else 388}[b]
            limit=F(g,1000)*(2-p)
        # Integer powers, with rational reduction before comparison.
        k = limit.denominator
        x = L**k
        y = S**k*b**limit.numerator
        assert (x < y if up else x > y), (b,d,p,L,limit)
        totals[b,d,p]=L
        print('moment',b,d,p,'upper' if up else 'lower',L,
              'approx.',format(log(L/S,b),'.8f'))
    assert len(totals)==39
    for (b,d),values in BARRIER.items():
        a,v,c = (F(x,100000) for x in values)
        C = F(416 if b==6 else 392,1000)
        t = F(101 if b==6 else 138,1000)
        assert (b-1)**t.denominator < b**(t.denominator-t.numerator)
        assert (2+4*t)*C>1
        assert 10*v-9*c>C and v>C*F(31,40) and 32*v-31*a>0
        print('secants',b,d,10*v-9*c-C,v-C*F(31,40),32*v-31*a)

def lost_terms():
    # x and y are lower endpoints of boxes for log_X p and log_X q.
    a,h,n=F('.414'),F('.171'),120
    step=(a-h)/n
    vals=[F(0)]*3
    for i in range(n):
        x=h+i*step
        for j in range(i+1):
            y=h+j*step
            if x+y>=a and x+y+2*step<=1-a:
                continue
            c=1-x-y
            w=max(F(0),(c/(2*y)-2*y/c)/2)
            for l in range(1,4):
                if l*y<c:
                    vals[l-1]+=step**2*w**(l-1)/(x*y*y)
    assert 6*h>1 and 2*a+h<1
    for x,z in zip(vals,[625,117,63]):
        assert x<F(z,1000)
    assert sum(vals)<F(81,100)
    upper=[-(-x.numerator*10**6//x.denominator) for x in vals]
    assert upper==[623922,116201,61989]
    print('sieve upper bounds rounded up in millionths:',upper)

def completion():
    # Numerical diagnostics only. They do not enter the integer certificates.
    from cmath import exp, pi
    error=0
    trials=0
    for b in [5,6,7,8]:
        X=b**3
        roots=[exp(2j*pi*v/X) for v in range(X)]
        for d in range(b):
            digits=[i for i in range(b) if i!=d]
            words=[[0]]
            for k in range(3):
                words.append([v*b+r for v in words[-1] for r in digits])
            def transform(k):
                Z=b**k
                return [sum(roots[i*j%Z*(X//Z)] for i in words[k])
                        /len(words[k]) for j in range(Z)]
            s=transform(3)
            for u in [1,2]:
                B,Y=b**u,b**(3-u)
                t=transform(3-u)
                allowed=set(words[u])
                for v in range(X):
                    r=v%B
                    w=B/len(allowed) if r in allowed else 0
                    for a in range(Y):
                        l=sum(s[i]*roots[-v*i%X] for i in range(a,X,Y))
                        z=w*t[a]*roots[-a*(v-r)%X]
                        error=max(error,abs(l-z))
                        trials+=1
    print('completion tests',trials,'max. absolute error',error)
    assert error<1e-12

def partitions():
    # Scaled integer models: check nesting for a variety of cutoffs, including
    # the small (non-asymptotic) cases of nontrivial inclusions.
    for b in (5,6,7,8):
        X=b**5
        for Q,Z in [(2,2),(3,5),(6,8),(7,12)]:
            previous=set(range(X))
            for Y in [b,b**2,b**3,b**4,b**5]:
                projected={a for a in range(Y)
                            if any(min(q*a%Y, -q*a%Y)<=Z
                                   for q in range(1,Q+1))}
                new={i for i in range(X) if i%Y in projected}
                assert new<=previous
                diff={a for a in range(Y) if a in previous and a not in new}
                assert previous-new=={a+l for a in diff for l in range(0,X,Y)}
                previous=new
    print('projection and lifting checks passed')

def ceil_power(X,a,c):
    """Least integer n with n**c >= X**a."""
    l,h=0,X
    while h-l>1:
        m=(l+h)//2
        if m**c >= X**a:
            h=m
        else:
            l=m
    return h

def decompositions():
    """Two independent finite identities before Fourier estimation."""
    vtests,btests=0,0
    losses=[0,0]
    for b in (5,6,7,8):
        X=b**5
        factors=[[] for _ in range(X)]
        divisors=[[] for _ in range(X)]
        for i in range(1,X):
            prime=i>=2 and not factors[i]
            for j in range(i,X,i):
                divisors[j].append(i)
                if prime:
                    factors[j].append(i)
        least=[f[0] if f else X for f in factors]
        z=ceil_power(X,171,1000)
        W=ceil_power(X,207,500)
        R=ceil_power(X,293,500)-1
        H=ceil_power(X,1,2)
        assert W**500>X**207 and (R+1)**500>X**293
        for n in range(1,X):
            g=int(least[n]>=z)
            lost=0
            for p in factors[n]:
                t=n//p
                if W<=p<H:
                    g-=least[t]>=p
                if not z<=p<W:
                    continue
                g-=least[t]>=z
                for q in factors[t]:
                    if z<=q<p and least[t//q]>=q:
                        if W<=p*q<=R:
                            g+=1
                        else:
                            lost+=1
                            losses[int(p*q>R)]+=1
            assert g+lost==(n==1 or (least[n]==n and n>=H))
            btests+=1
        if b not in (7,8):
            continue
        a,c=(77,250) if b==8 else (8,25)
        U=ceil_power(X,a,c)-1
        assert U**c<X**a<(U+1)**c
        mu=[(-1)**len(f) if all(n%(p*p) for p in f) else 0
            for n,f in enumerate(factors)]
        for n in range(1,X):
            # Compare each coefficient of log(p) without taking logs.
            for p in factors[n]:
                lhs=int(len(factors[n])==1)
                rhs=lhs*int(n<=U)
                for d in divisors[n]:
                    if not mu[d]:
                        continue
                    t=n//d
                    j=p
                    while t%j==0:
                        if d<=U:
                            rhs+=mu[d]
                            if j<=U:
                                rhs-=mu[d]
                        elif j>U:
                            rhs+=mu[d]
                        j*=p
                assert lhs==rhs,(b,n,p)
            vtests+=1
    assert min(losses)>0
    print('Vaughan and Buchstab inputs:',vtests,btests)
    print('Discarded terms below and above the interval:',*losses)

def union_counts(b,kmax):
    """Read primes first. Count ordinary expansions and exact-length zeros."""
    n=b**kmax
    sieve=bytearray([1])*n
    sieve[:2]=bytes(2)
    for p in range(2,isqrt(n-1)+1):
        if sieve[p]:
            sieve[p*p::p]=bytes((n-1-p*p)//p+1)
    out=[]
    count=[0]*b
    prime=2
    for k in range(1,kmax+1):
        start=count[0]
        while 0<prime<b**k:
            v,mask=prime,0
            while v:
                v,r=divmod(v,b)
                mask |= 1<<r
            for d in range(b):
                if not (mask>>d)&1:
                    count[d]+=1
            prime=sieve.find(b'\x01',prime+1)
        out.append([b,k,b**k,count[0]-start,*count])
    return out

def word_counts(b,rows):
    """Generate words in two blocks. A second sieve stores odd numbers."""
    kmax=len(rows)
    n=b**kmax
    half=n//2
    ok=bytearray([1])*half
    ok[0]=0
    for p in range(3,isqrt(n-1)+1,2):
        if ok[p//2]:
            j=p*p//2
            ok[j::p]=bytes((half-1-j)//p+1)
    for d in range(b):
        a=[[0]]
        for j in range((kmax+1)//2):
            a.append([b*t+i for t in a[-1] for i in range(b) if i!=d])
        for k,row in enumerate(rows,1):
            r=k//2
            base=b**r
            low=[[],[]]
            for t in a[r]:
                low[t%2].append(t//2)
            result=0
            for v in a[k-r]:
                w=v*base
                result+=sum(ok[w//2+t] for t in low[1-w%2])
            if k==1 and d!=2 or k>1 and d not in [0,2]:
                result+=1
            assert result==row[3 if d==0 else 4+d],(b,d,k,result,row)
    for k,row in enumerate(rows):
        assert row[4]==sum(s[3] for s in rows[:k+1])

def check_counts():
    for b,k in [(8,9),(7,9),(6,10),(5,11)]:
        rows=union_counts(b,k)
        for line in rows:
            print(*line)
        word_counts(b,rows)

if __name__ == '__main__':
    import sys
    if not __debug__:
        raise RuntimeError('Enable assertions by running without -O.')
    margins()
    lost_terms()
    check_moments()
    decompositions()
    partitions()
    completion()
    if '--quick' not in sys.argv:
        print('b k X fixed_zero then cumulative counts d=0,...,b-1')
        check_counts()
        print('Both prime-counting orders agree.')
    print('All requested finite checks passed.')
\end{verbatim}
\endgroup
\fi

\clearpage
\phantomsection

\end{document}